\documentclass[11pt,a4paper]{article}

\usepackage[margin=26mm,top=25mm,bottom=26mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\IfFileExists{microtype.sty}{\usepackage[expansion=false]{microtype}}{}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,enumitem,tikz}
\IfFileExists{needspace.sty}{\usepackage{needspace}}{%
  \newcommand{\Needspace}[1]{\par
    \ifdim\pagegoal<\maxdimen
      \ifdim\dimexpr\pagegoal-\pagetotal\relax<##1\relax\newpage\fi
    \fi}%
  \let\needspace\Needspace
}
\usetikzlibrary{arrows.meta}

\newcommand{\papertitle}{Circuit Lower Bounds for Sparse MCSP near the Magnification Threshold}
\newcommand{\paperauthor}{Arist Kojevnikov}
\newcommand*{\paperorcid}{0009-0008-3261-939X}
\newcommand{\paperdate}{4 January 2027}
\newcommand{\paperversion}{0.1.0}
\newcommand*{\paperdoi}{10.5281/zenodo.25966647}
\definecolor{link}{RGB}{24,56,123}
\definecolor{accent}{RGB}{0,96,98}
\definecolor{muted}{RGB}{81,104,119}
\usepackage[unicode,colorlinks,allcolors=link,
  pdftitle={\papertitle},pdfauthor={\paperauthor},
  pdfsubject={Circuit lower bounds for sparse MCSP and Gap-MCSP over the full binary basis},
  pdfkeywords={circuit complexity, MCSP, Gap-MCSP, hardness magnification, affine covers, gate elimination},
  pdflang={en},bookmarksopen,bookmarksopenlevel=1]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F_2}
\newcommand{\B}{B_2}
\newcommand{\E}{\mathbb E}
\newcommand{\MC}{\mathsf{MCSP}}
\newcommand{\gap}{\mathsf{Gap\mbox{-}MCSP}}
\newcommand{\EQ}{\mathsf{EQ}}
\newcommand{\AND}{\textnormal{\textsc{and}}}
\newcommand{\XOR}{\textnormal{\textsc{xor}}}
\newcommand{\OR}{\textnormal{\textsc{or}}}
\newcommand{\NOR}{\textnormal{\textsc{nor}}}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\eps}{\varepsilon}
\newcommand{\errp}{\varepsilon_{+}}
\newcommand{\errm}{\varepsilon_{-}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\step}[1]{\par\medskip\needspace{3\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}

\setlist{leftmargin=1.6em,topsep=4pt,itemsep=3pt,parsep=0pt}
\title{\papertitle}
\author{\paperauthor\thanks{%
  ORCID \href{https://orcid.org/\paperorcid}{\paperorcid}.
  This preprint is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0};
  accompanying code uses the \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.
  See Appendix~\ref{app:verify} for verification scope, Lean formalization, and use of AI.}}
\date{Version \paperversion, \paperdate%
  \ifx\paperdoi\empty\else
    \enspace\textperiodcentered\enspace\href{https://doi.org/\paperdoi}{DOI \paperdoi}%
  \fi}

\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\@title\par}
  \vspace{.9em}
  {\large\@author\par}
  \vspace{.45em}
  \@date\par
  \endgroup
  \smallskip}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Let $N=2^n$. For the Minimum Circuit Size Problem ($\MC[s]$) at linear threshold $s=n$, Chen, Li and Yang proved a hardness magnification theorem: ruling out randomized circuits over the full binary basis $\B$ of size $2N+O(N\log n/n)$ and per-input error $\exp(-\Omega(n\log n))$ would imply $\oplus\mathrm P\not\subseteq\mathrm{SIZE}(2^{m^c})$ for some $c>0$. We study how close unconditional lower bounds come to this threshold from both sides of the error model.

First, for every fixed integer $t\ge0$, distinguishing truth tables of $\B$-circuit size at most $n-1$ from those requiring more than $n-1+t$ gates needs $(2-o(1))N$ expected gates even for randomized circuits with false rejection probability $o(1)$ and false acceptance probability $o(1/N)$ on every promised input; deterministically this gives $2N-O(N/\sqrt n)$ at threshold $n$. This part is formalized in Lean~4. Second, when false acceptances are disallowed, we prove lower bounds strictly above $2N$ for randomized circuits at thresholds down to $a=(1-\delta)n$ and upper thresholds up to $b\le N/n^C$: an elementary proof without computer assistance achieves every fixed coefficient below $21/10$, and combining weighted gate potentials, repeated-read accounting, a revised fractional affine-cover certificate, and a tree of accepted continuations yields $\Pr[G>2.143N]\ge\alpha-R_n^{-c}$ for every acceptance probability $\alpha$ and $R_n=n/\max\{1,n-a\}\ge R_0$ (with limiting ratio $61849/28860\approx2.14307$). Finally, we prove the exact minimum Hamming distance $N/2^{\max(2,t+1)}$ from parity at budget $n-1+t$, and establish two quantitative barriers explaining why the gain above $2N$ disappears as soon as false acceptances are permitted: any $(2+\delta)N$ lower bound at error $N^{-2}$ forces an $\Omega(N)$ circuit lower bound for checking membership in the image of almost every linear hash from Chen, Li and Yang, and any pre-selected test family proving such a bound must contain $\Omega(N/(n\log n))$ positive tables.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Fix $n\ge2$ and $N=2^n$. All logarithms are binary unless written $\ln$. A truth table $X\in\{0,1\}^N$ is indexed by addresses $x\in\F^n$ in any fixed order. Both the \emph{inner} circuit (taking $n$ address bits and computing $x\mapsto X(x)$) and the \emph{outer} circuit (taking all $N$ bits of $X$ and outputting one decision bit) are nonuniform acyclic circuits over the full binary basis $\B$: each gate computes one of the sixteen binary Boolean functions of two earlier wires (possibly coinciding), constants and unrestricted fan-out are free, and size counts gates. Write $C(X)$ for the minimum inner gate count of $X$, and $Y_s=\{X\in\{0,1\}^N:C(X)\le s\}$. For integers $0\le a\le b$, the promise problem $\gap[a,b]$ requires accepting every $X\in Y_a$ and rejecting every $X\notin Y_b$, with arbitrary behavior in between; $\MC[s]=\gap[s,s]$. In inner circuits, negations can be absorbed into gates except possibly at the output wire, which affects $C(X)$ by at most one; our lower bounds in Sections~\ref{sec:two-sided}--\ref{sec:cappello} hold both with free output negation and when a final negation is charged.

A \emph{randomized outer circuit} is a distribution over deterministic outer circuits chosen independently of $X$. Write $G$ for its random gate count. Write $\errp$ for an upper bound on $\Pr[T(X)=0]$ over $X\in Y_a$ (false rejections), $\alpha=1-\errp$ for the corresponding acceptance guarantee, and $\errm$ for an upper bound on $\Pr[T(X)=1]$ over $X\notin Y_b$ (false acceptances).

\step{Motivation from hardness magnification.}
By Theorem~4.3 of Chen, Li and Yang~\cite{CLY}, ruling out randomized $\B$-circuits for exact $\MC[n]$ with maximum size at most $2N+O(N\log n/n)$ and per-input error at most $\exp(-\Omega(n\log n))$ would imply $\oplus\mathrm P\not\subseteq\mathrm{SIZE}(2^{m^c})$ for some $c>0$ (where $m$ is the input length in $\oplus\mathrm P$). In particular, any fixed constant gain $(2+\delta)N$ at error $N^{-2}$ suffices. Their contrapositive circuit achieves perfect completeness ($\errp=0$) by computing a short universal linear hash of $X$ in $2N+O(N\log n/n)$ gates and then testing whether the hash lies in the image of $Y_n$; collisions produce false acceptances with probability $\errm=\exp(-\Omega(n\log n))$.

Our results map the exact boundary around this magnification threshold $2N$: we approach $2N$ from below under error guarantees strong enough for~\cite{CLY}, we break past $2.143N$ for randomized circuits at threshold $n$ when $\errm=0$, and we isolate the exact hashing barrier that separates the two regimes.

\begin{theorem}[Two-sided error up to $2N$]\label{th:twosided}
Fix an integer $t\ge0$, and consider randomized $\B$-circuits solving $\gap[n-1,n-1+t]$ with error bounds $\errp=o(1)$ and $\errm=o(1/N)$. Then
\[
  \E G\ge (2-o(1))N.
\]
In particular, this holds for exact $\MC[s]$ at every threshold $n-1\le s\le n-1+t$. For deterministic circuits, putting $k=\max\{2,t+1\}$,
\[
  G\ge 2N-O_t\!\left(N\,n^{-1/2^{k-1}}\right),
\]
which gives $G\ge 2N-O(N/\sqrt n)$ for $\MC[n]$.
\end{theorem}

Theorem~\ref{th:twosided} resolves the computer-assisted premises of Wittcop~\cite{W} for all arities, raises his deterministic coefficient at threshold $n$ from $3/2$ to $2$, and tolerates errors $\errp=o(1)$ and $\errm=o(1/N)$ covering the error regime $\exp(-\Omega(n\log n))$ of~\cite{CLY}. The finite form (Theorem~\ref{th:finite}) and Theorem~\ref{th:twosided} are formally verified in Lean~4 (Appendix~\ref{app:verify}).

\begin{theorem}[Above $2.143N$ with perfect soundness]\label{th:2143}
Fix any $2<\lambda<61849/28860\approx2.143070$ (for example $\lambda=2143/1000$). There exist constants $c,C>0$ and $R_0>1$ such that for all sufficiently large $n$ and all integers $a\le b\le N/n^C$ with
\[
  R_n:=\frac{n}{\max\{1,n-a\}}\ge R_0,
\]
every randomized $\B$-circuit accepting every $X\in Y_a$ with probability at least $\alpha$ and rejecting every $X\notin Y_b$ with probability one satisfies
\[
  \Pr[G>\lambda N]\ge \alpha-R_n^{-c},
  \qquad
  \E G\ge(\alpha-R_n^{-c})\lambda N.
\]
In particular, at $a=n-1$ or $a=n$ we have $R_n=n$, and for deterministic circuits there is $\delta>0$ such that every circuit solving $\gap[a,b]$ with $(1-\delta)n\le a\le b\le N/n^C$ has size greater than $2.143N$. If the inner circuit uses the charged De Morgan basis (binary \AND{}, \OR{}, unary \textnormal{\textsc{not}}, and constants at cost one each) while the outer basis remains $\B$, the same bounds hold with $\floor{a/4}$ in place of $a$.
\end{theorem}

Notice that $a=\floor{N^\beta/(10n)}$ and $b=\floor{N^\beta}$ (the inner thresholds of the Oliveira--Pich--Santhanam magnification theorem~\cite{OPS} for any fixed $0<\beta<1$) satisfy $R_n=n$ and $b\le N/n^C$, so deterministic $\gap[\floor{N^\beta/(10n)},\floor{N^\beta}]$ requires more than $2.143N$ gates (still linear rather than the $N^{1+\eta}$ needed in~\cite{OPS}). Moreover, as shown in Section~\ref{sec:tree}, the bound in Theorem~\ref{th:2143} also allows exponentially tiny false acceptance probability $\errm=\beta$ at a penalty of $2^{N-H'}\beta$ where $H'=H+\ceil{N/n^{C-1}}$, and for $a\ge(3+\eta)n$ the tail $R_n^{-c}$ improves to $2^{-c_\eta a/\log a}$ using the linear codes of~\cite{Dense}. We also present in Section~\ref{sec:elementary} a shorter, fully elementary proof of Theorem~\ref{th:2143} for every $\lambda<21/10$ that avoids any computer-checked induction table.

\begin{theorem}[Parity distance and the CLY22 hashing barrier]\label{th:barrier}
Let $\pi(x)=\bigoplus_{i=1}^n x_i$ be the parity function on $n\ge2$ bits.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every integer $0\le t\le n-1$, the minimum nonzero Hamming distance from $\pi$ to a function in $Y_{n-1+t}$ is exactly $N/2^{\max(2,t+1)}$. Consequently, fixing $O(2^t n\log n)$ entries restricts $\gap[n-1,n-1+t]$ to $\NOR$ on the remaining $K=N-O(2^t n\log n)$ coordinates; for fixed $t\ge0$ and error $\eps\in[2^{-N},1/3]$, this yields approximate degree $\Omega(\sqrt{N\log(1/\eps)})$.
\item Fix $\delta>0$. Suppose no randomized $\B$-circuit of maximum size $(2+\delta)N$ solves $\gap[a,b]$ with per-input error at most $N^{-2}$. For any distribution on linear maps $M_v:\F^N\to\F^k$ computable uniformly in $2N+o(N)$ gates with $\Pr_v[M_v X\in M_v(Y_a)]\le\eps_0$ for all $X\notin Y_b$, the probability over $v$ that membership $z\in M_v(Y_a)$ on reachable $z$ can be decided in $\delta N/2$ gates is strictly less than $N^2\eps_0$ for large $n$. In particular, for the hash family of~\cite[Theorem~3.9]{CLY} at $a=b=n$ ($k=O(n\log n)$, $\eps_0=2^{-\Omega(n\log n)}$), any pre-selected test set $F_n=F_n^+\cup F_n^-$ with $|F_n^-|=2^{o(n\log n)}$ ruling out deterministic circuits of size $(2+\delta)N$ must satisfy $|F_n^+|=\Omega(N/(n\log n))$.
\end{enumerate}
\end{theorem}

\step{Comparison with previous work.}
Table~\ref{tab:compare} summarizes the state of the art for sparse MCSP over the full binary basis $\B$ near linear inner thresholds. (At dense thresholds $s=\Theta(N/n)$, superlinear deterministic lower bounds $\Omega(N(\log N)^\sigma)$ are known~\cite{Superlinear} and linear randomized bounds $(3-o(1))N$ hold at $s=\floor{N/n}$~\cite{Dense,KavDense}.)

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll@{}}
\toprule
Source & Thresholds $(a,b)$ & Error model & Outer $\B$-size bound \\
\midrule
Wittcop~\cite{W} & $n-1$ (also $n,n+1^\dagger$) & deterministic & $2N-o(N)$ at $n-1$; $1.5N$ at $n^\dagger$ \\
Thistlethwaite~\cite{T} & $\ceil{n^{5/3}}\le a\le b\le N/2^{\floor{n/k}}$ & $\errm=0$, $\errp\le 1/N$ & $(2+\frac{\log 7-2}{14}-o(1))N\approx 2.0577N$ \\
Kavanagh~\cite{KavSparse} & $(n-a)_+=o(n)$, $b\log b=o(N)$ & nondet.\ ($\errm=0$) & $(83/40-o(1))N=2.075N$ \\
Cappello~\cite{Cap} & $n-1\le a\le b\le N/2^{\floor{n/k}}$ & deterministic & $(1943/910-o(1))N\approx 2.1352N$ \\
\midrule
Theorem~\ref{th:twosided} & $a=n-1$, $b=n-1+t$ & $\errp=o(1)$, $\errm=o(1/N)$ & $\E G\ge(2-o(1))N$ (Lean~4) \\
Section~\ref{sec:elementary} & $R_n\ge R_0$, $b\le N/n^C$ & $\errm=0$, any $\alpha$ & $\Pr[G>\lambda N]\ge\alpha-R_n^{-c}$, $\lambda<2.1$ \\
Theorem~\ref{th:2143} & $R_n\ge R_0$, $b\le N/n^C$ & $\errm=0$, any $\alpha$ & $\Pr[G>2.143N]\ge\alpha-R_n^{-c}$ \\
\bottomrule
\end{tabular}
\caption{Lower bounds for sparse $\gap[a,b]$ over $\B$. Entries marked $^\dagger$ in~\cite{W} relied on computer-assisted premises on $\EQ_d$ proved unconditionally in Lemma~\ref{lem:eq}. For Theorem~\ref{th:2143} the limiting ratio is $61849/28860\approx2.14307$.}\label{tab:compare}
\end{table}

\step{Guide to the paper.}
The sections are modular:
\begin{itemize}
\item Section~\ref{sec:two-sided} proves Theorem~\ref{th:twosided} completely independently of the rest of the paper.
\item Section~\ref{sec:tree} constructs the cheap table distribution and the tree of accepted continuations used for randomized circuits with $\errm=0$.
\item Section~\ref{sec:elementary} combines Section~\ref{sec:tree} with an elementary affine-cover and shifted-record argument to prove the $21/10\,N$ bound without any computer certificate. Readers interested only in Theorem~\ref{th:2143} may skip Section~\ref{sec:elementary} entirely.
\item Section~\ref{sec:cappello} gives the self-contained proof of Theorem~\ref{th:2143} ($2.143N$), adapting the credit and pivoting inequalities of Cappello~\cite{Cap} to a weighted gate potential $\Phi=s-dh$, sharpening the fractional affine-cover certificate to $\tau=83/10$, and introducing new bounds for doubly-read mixed coordinates entering \AND{} gates. Appendix~\ref{app:cert} records the complete 87-row induction certificate.
\item Section~\ref{sec:barrier} proves Theorem~\ref{th:barrier}, and Appendix~\ref{app:verify} documents the Lean~4 formalization, Python checks, and use of AI.
\end{itemize}

\section{Two-sided error up to \texorpdfstring{$2N$}{2N}}\label{sec:two-sided}

In this section we identify a truth table with its support $S\subseteq\{0,1\}^n$ and write $C(S)$ for its minimum inner $\B$-gate count with free negations; for all positive test tables below, input and output signs can be absorbed into gate tables, so charging an output negation does not change the bounds.

\subsection{Exact cost of two points}\label{sec:two-points}
Let $\EQ_d:\{0,1\}^d\to\{0,1\}$ accept exactly $0^d$ and $1^d$.

\begin{lemma}\label{lem:eq}
For every integer $d\ge2$, $C(\EQ_d)=2d-3$.
\end{lemma}
\begin{proof}
Comparing each bit $x_2,\dots,x_d$ with $x_1$ and conjoining the $d-1$ equalities uses $2d-3$ gates.

For the lower bound, take a minimum circuit for $\EQ_d$ with all gates reaching the output. Call a wire \emph{varying} if it takes different values on $0^d$ and $1^d$, and \emph{stable} otherwise. Complement wires so that every wire evaluates to $0$ on $0^d$ (including the output), absorbing changes into gate masks and the final sign. Thus the normalized output is $0$ on $0^d$ and $1^d$ and $1$ elsewhere.

Classify gates by the number of stable parents and whether the output varies: let $a$ count varying gates with two varying parents (each must be a signed \AND{} or \OR{} with values $0,1$ on $00,11$, since projections are redundant); let $b$ count stable gates with two varying parents; let $c$ count varying gates with one stable parent; and let $e,f$ count stable gates with two and one stable parents, respectively. Every stable gate except the output feeds at least one argument slot, so $b+e+f-1\le c+2e+f$, whence
\[
  g=a+b+c+e+f\ge a+2b-1.
\]
We claim $a+2b\ge 2d-2$. Assign symbols to the $d$ inputs and the $a$ varying gates on two varying parents, keeping their $a$ equations $z=x\land y$ or $z=x\lor y$. Set every stable wire to $0$. A varying gate with one stable parent copies its varying parent, so propagate that symbol. A stable gate with at least one stable parent outputs $0$ automatically when that parent is $0$, because any varying parent takes both values on $\{0^d,1^d\}$. For each of the $b$ stable gates on two varying parents, identify the two parent symbols (making them equal forces the required output $0$). This leaves $m\ge d+a-b$ symbols and $a$ equations. Every solution extends by induction over the gates to a consistent circuit evaluation with normalized output $0$, hence must be one of the two constant assignments $0$ or $1$.

We show that any such system satisfies $2m\le 3a+2$. While $m>1$, no symbol can be absent, and no symbol can occur once solely on a right-hand side (flipping it in the all-zero assignment for an \AND{}, or in the all-one assignment for an \OR{}, produces a nonconstant solution). If a symbol occurs once as a left-hand side, delete it together with its equation; every solution of the reduced system still extends uniquely. Repeat until either $m=1$ (where $2m\le 3a+2$ holds trivially) or every symbol occurs at least twice (giving $2m\le 3a$ counting with multiplicity). Restoring each deleted equation adds $2$ to $2m$ and $3$ to $3a$. Hence $2(d+a-b)\le 3a+2$, so $a+2b\ge 2d-2$ and $g\ge 2d-3$.
\end{proof}

\begin{corollary}\label{cor:two}
For distinct $x,y\in\{0,1\}^n$ at Hamming distance $r\ge1$ and $n\ge2$, $C(\{x,y\})=n+r-3$. Moreover, if $i,j,v\in\{0,1\}^n$ are distinct and $\dist(v,i)>t+2$ and $\dist(v,j)>t+2$, then $C(\{i,j,v\})>n-1+t$.
\end{corollary}
\begin{proof}
For $r=1$ a conjunction of $n-1$ literals is tight. For $r\ge2$, fixing the $n-r$ coordinates where $x,y$ agree eliminates at least one gate per coordinate (each is essential when fixed) and reduces to $\EQ_r$ up to signs; conversely, conjoining $\EQ_r$ with those $n-r$ literals gives $n+r-3$. For three points, fix a coordinate separating $i$ and $j$ to the bit of $v$; the two cofactors have supports of sizes two and one, and the pair has distance $r>t+2$, eliminating at least one gate and leaving cost at least $(n-1)+r-3$, so the total exceeds $n-1+t$.
\end{proof}

\subsection{Isolated inputs and products of pairs}\label{sec:products}
An accepting input of $f$ is \emph{isolated} if every Hamming neighbor is rejected.

\begin{lemma}\label{lem:isolates}
Let $f:\F^n\to\F$ depend on all $n\ge2$ inputs, have $\F$-degree $d$, and satisfy $C(f)\le n-1+t$. Then $f^{-1}(1)$ is a disjoint union of at most $2^{t+n-d}$ unate sets. If $|f^{-1}(1)|$ is odd, then $f$ has at most $\max\{1,2^t-1\}$ isolated accepting inputs.
\end{lemma}
\begin{proof}
Remove dead and unary gates. With $g\le n-1+t$ gates, the $2g$ operand slots read all $n$ inputs and all $g-1$ nonoutput gates, so at most $g-n+1\le t$ distinct signals have fan-out greater than one. Mark these signals. For each assignment to the marks, replace every read of a mark by its prescribed constant, test that each mark equals its value, and require acceptance at the output. The conjunction of these tests is a read-once formula on all $n$ variables recognizing the accepting inputs consistent with the mark assignment.

Before simplifying constants, this read-once formula has $n$ variable leaves and $n-1$ internal nodes whose two child subtrees both contain variables; let $r$ count the signed \XOR{} gates among these $n-1$ nodes (independent of the mark assignment). Each such formula has $\F$-degree at most $n-r$ (by induction, \XOR{} takes the maximum of two positive degree bounds rather than the sum, saving at least one). Since $f$ is the $\F$-sum of these disjoint indicators, $d\le n-r$, so $r\le n-d$. Prescribing one child value at each of the $r$ gates splits the accepting set into at most $2^{t+r}\le 2^{t+n-d}$ disjoint sets. In each part every remaining \XOR{} has a constant operand after constant propagation, while all other gates are unate and each variable has a unique path, so every part is unate.

Up to input signs, a unate set is monotone increasing; if it contains an isolated point of $f$, it must be a singleton. When $|f^{-1}(1)|$ is odd, every variable is essential and $d=n$ (the full monomial coefficient equals $|f^{-1}(1)|\bmod 2=1$). For $t=0$ there is one part; for $t\ge1$ there are at most $2^t$ parts, and if all $2^t$ were singletons then $|f^{-1}(1)|$ would be even.
\end{proof}

\begin{lemma}\label{lem:box}
Let $2k\le n$ and $k\ge\max\{2,t+1\}$. For any $z\in\F^n$ and $k$ disjoint coordinate pairs $(a_i,b_i)$, set
\[
  S=\bigl\{z\xor e_{j_1}\xor\cdots\xor e_{j_k}:j_i\in\{a_i,b_i\}\bigr\},
\]
where $e_j$ is the $j$th standard basis vector. Then $C(S)\le n-1$, whereas $C(S\triangle\{v\})>n-1+t$ for every $v\in\F^n$.
\end{lemma}
\begin{proof}
Relative to $z$, membership in $S$ tests $k$ two-bit parities and conjoins them with the $n-2k$ fixed literals, using $k+(n-k-1)=n-1$ gates. The $2^k$ words of $S$ are pairwise nonadjacent. Deleting one leaves $2^k-1$ isolated words. An outside word $v\notin S$ has at most two neighbors in $S$ (to reach $S$ in one flip it must violate exactly one condition, and at most two flips repair a pair parity). Hence $S\triangle\{v\}$ has odd size and at least $2^k-2>\max\{1,2^t-1\}$ isolated words. Apply Lemma~\ref{lem:isolates}.
\end{proof}

\subsection{The restriction game and proof of Theorem~\ref{th:twosided}}\label{sec:game}
Set $R_{\mathrm{ball}}=t+2$, $V_{\mathrm{ball}}=\sum_{i=0}^{R_{\mathrm{ball}}}\binom ni$, $k=\max\{2,t+1\}$, and $m=\floor{n/k}$.

\begin{theorem}[Finite two-sided bound]\label{th:finite}
For every $n\ge2k$ and every randomized $\B$-circuit for $\gap[n-1,n-1+t]$ with error bounds $\errp,\errm$,
\[
\frac{\E G}{N}\ \ge\ 2-4\errp-(N-1)\errm-\frac{4V_{\mathrm{ball}}+4}{N}-\sqrt{2V_{\mathrm{ball}}\errm}
 -\left(\frac{k}{m}+\sqrt{\errp+2^k V_{\mathrm{ball}}\errm}\right)^{1/2^{k-1}}.
\]
\end{theorem}
\begin{proof}
Fix a draw $T$ of the outer circuit and write $T_F$ for its restriction setting coordinates outside $F\subseteq\F^n$ to $0$. If $T(\varnothing)=0$, set $F_0=\varnothing$. Otherwise form $F_0$ from $\F^n$ by removing every $i$ with $T(\{i\})=0$ and one endpoint of every pair $\{i,j\}$ with $\dist(i,j)>R_{\mathrm{ball}}$ and $T(\{i,j\})=1$. By Corollary~\ref{cor:two},
\[
  \E|F_0|\ge N-2N\errp-\binom N2\errm.
\]
For any $F\subseteq F_0$, two inessential coordinates of $T_F$ lie within distance $R_{\mathrm{ball}}$ (otherwise setting both to $1$ would disagree with $T_F(\varnothing)=1$). Thus $T_F$ has at most $V_{\mathrm{ball}}$ inessential coordinates.

\step{One restriction.}
While $|F|>V_{\mathrm{ball}}+2$, take a minimum circuit for $T_F$. It has at least three essential inputs. Let its topologically first gate read distinct inputs $i,j$. If either has another reader, setting that input to $0$ removes at least two gates. Otherwise $i,j$ occur only in this gate. If the gate is a signed \XOR{}, toggling both $i,j$ leaves $T_F$ unchanged; record an \XOR{} step. If the gate is nonaffine and setting either input to $0$ makes it constant, fix that input to $0$, eliminating the gate and at least one reader (since $\ge3$ inputs are essential). In the remaining case the gate has the same value on $01,10,11$; record an \OR{} step. In both recorded steps fix $i$ to $0$, removing at least one gate. In both recorded steps $T_F(\{i,j\})=1$ (by comparison with $\varnothing$ or $\{i\}$), so $\dist(i,j)\le R_{\mathrm{ball}}$. Letting $X$ count \XOR{} steps and $P$ be the set of removed coordinates $i$ of \OR{} steps, summing over the game gives
\begin{equation}\label{eq:game}
  G\ge 2(|F_0|-V_{\mathrm{ball}}-2)-X-|P|.
\end{equation}

\step{Bounding \XOR{} steps.}
Let $A$ count ordered triples $(i,j,v)$ with $1\le\dist(i,j)\le R_{\mathrm{ball}}$, $\dist(v,i)>R_{\mathrm{ball}}$, $\dist(v,j)>R_{\mathrm{ball}}$, and $T(\{i,j,v\})=1$. By Corollary~\ref{cor:two}, $\E A\le N^2 V_{\mathrm{ball}}\errm$. At an \XOR{} step with $a$ remaining \XOR{} steps (including the current one), all $a$ removed coordinates are still free, and at least $(a-2V_{\mathrm{ball}})_+$ of them lie outside both radius-$R_{\mathrm{ball}}$ balls; each such $v$ satisfies $T(\{i,j,v\})=T(\{v\})=1$. Different steps have distinct $i$, so
\[
  A\ge\sum_{a=1}^X(a-2V_{\mathrm{ball}})_+\ge (X-2V_{\mathrm{ball}})_+^2/2,
  \qquad
  \E X\le 2V_{\mathrm{ball}}+N\sqrt{2V_{\mathrm{ball}}\errm}.
\]

\step{Bounding \OR{} steps.}
Fix $k$ disjoint groups of $m$ address coordinates. Draw $z\in\F^n$ uniformly and $a_i,b_i$ independently and uniformly with replacement from group $i$. Call a draw \emph{proper} if $a_i\ne b_i$ for all $i$; it defines a box $S$ as in Lemma~\ref{lem:box}. Let $L(T)$ be the probability of a proper draw for which $T(S)=0$ or $T(S\triangle\{v\})=1$ for some $v$ within distance $R_{\mathrm{ball}}$ of $S$. By Lemma~\ref{lem:box}, $\E L(T)\le \errp+2^k V_{\mathrm{ball}}\errm$.

Every proper draw with $S\subseteq P$ contributes to $L(T)$: at the first step removing a member $i\in S$, all of $S$ and its partner $j$ are free, $\dist(i,j)\le R_{\mathrm{ball}}$, and the \OR{} identity forces $T(S)=T(S\triangle\{j\})$. To relate $|P|/N$ to $L(T)$, define $f_z(j_1,\dots,j_k)=\mathbf 1_P(z\xor e_{j_1}\xor\cdots\xor e_{j_k})$. Given $z$ and the first $k-1$ pairs $(a_i,b_i)$, let $W$ be the fraction of indices in group $k$ for which all $2^{k-1}$ combinations of the preceding pairs lie in $P$. Repeatedly duplicating one group index and applying Jensen's inequality conditional on $z$ and the other indices gives $(|P|/N)^{2^{k-1}}\le\E W$. The first $k-1$ pairs fail to be proper with probability at most $(k-1)/m$; otherwise two independent indices in group $k$ are distinct and both lie in the $W$-fraction with probability $W(W-1/m)$, and each such outcome is counted in $L(T)$. Since $mW\in\mathbb N$, $W\le 1/m+\sqrt{W(W-1/m)}$, whence
\[
  (|P|/N)^{2^{k-1}}\le k/m+\sqrt{L(T)},
  \qquad
  \frac{\E|P|}{N}\le\left(\frac{k}{m}+\sqrt{\errp+2^k V_{\mathrm{ball}}\errm}\right)^{1/2^{k-1}}.
\]
Combining with~\eqref{eq:game} completes the proof of Theorem~\ref{th:finite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:twosided}]
For fixed $t$, $V_{\mathrm{ball}}=O_t(n^{t+2})$ and $k/m=O_t(1/n)$, so Theorem~\ref{th:finite} yields both the randomized and deterministic assertions. The same calculation yields $\E G\ge(2-o(1))N$ even for growing $t$ with $2^t=o(\log n)$ whenever $\errp,\errm\le N^{-1-\delta}$ for a fixed $\delta>0$.
\end{proof}

\section{Cheap table laws and the tree of accepted continuations}\label{sec:tree}

We now turn to lower bounds strictly above $2N$ under perfect soundness ($\errm=0$). Throughout Sections~\ref{sec:tree}--\ref{sec:cappello}, a \emph{catalog} is any set containing all words accepted by a given deterministic outer circuit. By padding to $b$ gates, specifying 16 masks and two earlier wires per gate, and selecting an output wire and sign,
\[
  |Y_b|\le 2(n+b+2)\bigl[16(n+b+2)^2\bigr]^b\le 2^H,
  \qquad H=O\bigl((b+1)\log(n+b+2)\bigr).
\]
Since there are finitely many negative inputs and each is rejected with probability one, almost every draw of a randomized outer circuit with $\errm=0$ has a catalog of size at most $2^H$.

\step{Allowing exponentially small false acceptance probability.}
Suppose a randomized test has false acceptance probability at most $\beta$ on each $X\notin Y_b$. Setting $H'=H+\ceil{N/n^{C-1}}$, the expected number of accepted negative words is at most $2^N\beta$, so by Markov's inequality a draw accepts at most $2^{H'}$ negative words (and at most $2^{H'+1}$ words overall) with probability at least $1-2^{N-H'}\beta$. Replacing $H$ by $H'+1$ preserves the growth condition $n^{2(D_*+1)}(H'+1)=o(N)$ for $C=2D_*+4$, subtracting $2^{N-H'}\beta$ from the probability lower bound in Theorem~\ref{th:2143}.

\subsection{Cheap tables with shared address parities}\label{sec:law}
Fix constants $h_{\mathrm{pin}},D_*\ge1$ and set $J=1+D_*(h_{\mathrm{pin}}+1)$. To prove $\Pr[G>\lambda N]\ge\alpha-R_n^{-c}$ for some $c>0$ and $R_0>1$, it suffices to show that along any sequence with $R_n\to\infty$ and $b\le N/n^C$, no deterministic circuit of size at most $\lambda N$ and catalog size at most $2^H$ accepts a distribution on $Y_a$ (chosen before the circuit) with probability $2^{-p}$ where $p=o(\log R_n)$. Indeed, averaging over the random circuit then gives $\alpha\le\Pr[G>\lambda N]+R_n^{-c}$. Set
\[
  t_{\mathrm{ind}}=\floor{\frac{\log R_n}{12J}}, \qquad r=4t_{\mathrm{ind}}.
\]

\begin{lemma}[Cheap table list]\label{lem:law}
For every sufficiently large $n$ along a sequence with $R_n\to\infty$, there is a list of $n^4$ binary tables of length $N$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item On any $j\le t_{\mathrm{ind}}$ distinct addresses, a uniform entry of the list has total variation distance at most $2^{-3t_{\mathrm{ind}}}$ from $j$ independent fair bits.
\item Every pointwise Boolean function of any $J$ entries of the list (allowing repetitions) has inner $\B$-cost at most $a$.
\end{enumerate}
\end{lemma}
\begin{proof}
Draw $n^4$ independent tables $x\mapsto g(Ax)$, where $A\in\F^{r\times n}$ and $g:\F^r\to\F$ have independent uniform entries. For distinct $x,y\in\F^n$, $\Pr[Ax=Ay]=2^{-r}$. On any $j\le t_{\mathrm{ind}}$ distinct addresses, the collision probability is at most $\binom{t_{\mathrm{ind}}}{2}2^{-4t_{\mathrm{ind}}}\le 2^{-3t_{\mathrm{ind}}-1}$, and conditioned on no collision the values of $g$ are independent fair bits. By Hoeffding's inequality and a union bound over at most $2^{O(t_{\mathrm{ind}} n)}$ address-pattern pairs, every empirical pattern frequency is within $2^{-4t_{\mathrm{ind}}}$ of its expectation except with probability at most $2^{O(t_{\mathrm{ind}} n)}\exp(-2n^4 2^{-8t_{\mathrm{ind}}})=o(1)$ (using $t_{\mathrm{ind}}\le(\log n)/12$, so $n^4 2^{-8t_{\mathrm{ind}}}\ge n^{10/3}$). Summing half the absolute errors over at most $2^{t_{\mathrm{ind}}}$ patterns gives~(i).

For~(ii), stack the matrices of the distinct entries in a given $J$-tuple. The stacked matrix has at most $4Jt_{\mathrm{ind}}\le(\log R_n)/3$ rows, so each of its $n$ columns vanishes independently with probability at least $R_n^{-1/3}$. By a multiplicative Chernoff bound and a union bound over all $n^{4J}$ tuples, simultaneously for every tuple at least $n/(2R_n^{1/3})$ columns vanish except with probability at most $n^{4J}\exp(-n/(8R_n^{1/3}))=o(1)$ (since $R_n\le n$). For any fixed tuple, group equal nonzero columns; with $u$ nonzero columns and $v\le 2^{4Jt_{\mathrm{ind}}}\le R_n^{1/3}$ distinct nonzero types, computing all group parities takes $u-v$ gates, combining them into the at most $4Jt_{\mathrm{ind}}$ linear forms takes at most $4Jt_{\mathrm{ind}}(v+1)$ gates, and evaluating any Boolean function on those forms by a disjunction of minterms (including output negation if charged) takes $O(Jt_{\mathrm{ind}} 2^{4Jt_{\mathrm{ind}}})$ gates. Hence the total inner cost is at most
\[
  n-\frac{n}{2R_n^{1/3}}+O(R_n^{1/3}\log R_n)\le n-\frac{n}{R_n}\le a
\]
uniformly for all $R_n\in[R_0,n]$ as $R_n\to\infty$.
\end{proof}

\step{Independent layers.}
Draw $J=1+D_*(h_{\mathrm{pin}}+1)$ entries from the list of Lemma~\ref{lem:law} independently with replacement. Group the first $D_*(h_{\mathrm{pin}}+1)$ entries into $D_*$ \emph{masks}, each consisting of $h_{\mathrm{pin}}$ selector tables and one value table; a mask pins address $x$ when all $h_{\mathrm{pin}}$ selectors equal $1$, assigning the value table's bit. The \emph{overlay} applies the first pinning mask at each address and defaults to the last table. By Lemma~\ref{lem:law}(ii), every overlay lies in $Y_a$. Under the ideal law (independent fair bits everywhere), each mask pins each coordinate independently with probability $\theta=2^{-h_{\mathrm{pin}}}$ to a fair bit, and the overlay is uniform.

\subsection{Restoring local uniformity and building the continuation tree}\label{sec:cont-tree}
At a stage with $w=\Omega(N)$ live coordinates and $J'\le J$ remaining tables, let $E$ be an event on the remaining table indices of reference probability $2^{-p}$ with $p=o(t_{\mathrm{ind}})$. The \emph{vector} at a live coordinate is its $J'$-bit tuple of individual table values. By independence across tables and Lemma~\ref{lem:law}(i), on any $j\le t_{\mathrm{ind}}/J$ distinct live coordinates the vector distribution is within $J2^{-3t_{\mathrm{ind}}}$ of uniform, so every pattern has unconditional probability at most
\begin{equation}\label{eq:uncond}
  2^{-J'j}+J2^{-3t_{\mathrm{ind}}}\le 2^{1-J'j}.
\end{equation}

\begin{lemma}[Restoring local uniformity]\label{lem:restore}
By prescribing the vectors on $o(t_{\mathrm{ind}})$ live coordinates and intersecting $E$ with these prescriptions, one retains an event of probability $2^{-o(t_{\mathrm{ind}})}$ under which the conditional vector law on every fixed number of remaining live coordinates is within $o(1)$ of uniform, uniformly over the choice of coordinates.
\end{lemma}
\begin{proof}
Pick an integer $m\to\infty$ slowly enough that $m^2(p+1)=o(t_{\mathrm{ind}})$. While some $j\le m$ unused live coordinates have conditional vector law at total variation distance greater than $1/m$ from uniform, some pattern on them has conditional probability at least $(1+1/m)2^{-J'j}$ (otherwise the sum of positive deviations is strictly less than $1/m$). Intersect $E$ with this pattern and discard those $j$ coordinates. After $s$ steps affecting $u\le ms$ disjoint coordinates, the refined event has probability at least $2^{-p}(1+1/m)^s 2^{-J'u}$. Since $\log_2(1+1/m)\ge 1/m$ for all integers $m\ge1$, reaching $s=\ceil{2m(p+1)}$ would give $u\le ms=o(t_{\mathrm{ind}})$ and probability at least $2^{2-J'u}$, contradicting~\eqref{eq:uncond}. Thus termination occurs with $u=o(t_{\mathrm{ind}})$ and probability at least $2^{-p-J'u}=2^{-o(t_{\mathrm{ind}})}$.
\end{proof}

To keep the list length polynomial even when the underlying table space is large (and to minimize the exponent $C$ in $b\le N/n^C$), we subsample a fixed-depth tree of accepted continuations before running the descent.

\begin{proposition}[Tree of accepted continuations]\label{prop:tree}
Fix $D_*\ge1$, $h_{\mathrm{pin}}\ge1$, and $C=2D_*+4$. Suppose a deterministic circuit on $N$ bits with catalog size at most $2^H$ ($b\le N/n^C$) accepts the $D_*$-mask overlay of Lemma~\ref{lem:law} with probability $2^{-p}$, $p=o(t_{\mathrm{ind}})$. Then there is a rooted tree of depth $D_*$ (branching factor $n^2$) where each node $\nu$ carries:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a set of $o(t_{\mathrm{ind}})$ prescribed restoration coordinates (with known overlay values), a list $L_\nu$ of at most $2n^{2(D_*+1)}$ accepted words on the remaining live coordinates (so $|L_\nu|(H+1)=o(N)$), and a distinguished subsample $S_\nu\subseteq L_\nu$ of size $n^2$ whose marginals on every fixed number of live coordinates are within $o(1)$ of uniform, uniformly over coordinates;
\item at every internal node $\nu$, a list of $n^2$ mask prefixes (indexing its children) whose single- and two-coordinate pin distributions match the ideal $\theta=2^{-h_{\mathrm{pin}}}$ law within $o(1)$ uniformly;
\item for every child $\nu'$ of $\nu$ with mask prefix $A$, every word in $L_{\nu'}$ extends---by inserting the pins of $A$ and the restoration values of $\nu'$---to a word in $L_\nu$.
\end{enumerate}
\end{proposition}
\begin{proof}
Construct the tree top-down. At a node $\nu$ with live event $E_\nu$ of probability $2^{-p_\nu}$ ($p_\nu=o(t_{\mathrm{ind}})$), apply Lemma~\ref{lem:restore} (choosing $k_\nu\to\infty$ uniformly per depth level using an upper bound on $p_\nu$). This fixes $o(t_{\mathrm{ind}})$ restoration coordinates and yields a refined event $E'_\nu$ of probability $2^{-o(t_{\mathrm{ind}})}$.

Draw $n^2$ independent overlays from the conditional law on $E'_\nu$ to form $S_\nu$. Testing all patterns on at most $\floor{\log\log n}$ live coordinates requires at most $2^{O(n\log\log n)}$ tests; by Hoeffding's inequality each fails to stay within $n^{-1/4}$ of its conditional mean with probability at most $2\exp(-2n^{3/2})$, so a valid $S_\nu$ exists.

If depth is less than $D_*$, let $A$ be the next mask's index tuple. Discard prefixes $A$ with $\Pr[E'_\nu\mid A]<\Pr[E'_\nu]/k_\nu$; their conditional probability under $E'_\nu$ is at most $1/k_\nu$, so renormalizing changes single- and two-coordinate mask marginals by $o(1)$, while every retained prefix leaves continuation probability at least $\Pr[E'_\nu]/k_\nu=2^{-o(t_{\mathrm{ind}})}$. Drawing $n^2$ retained prefixes reproduces all $O(N^2)$ one- and two-coordinate mask marginals within $n^{-1/4}$ by Hoeffding's inequality. Each selected prefix defines a child node $\nu'$.

Finally, form the lists $L_\nu$ bottom-up: set $L_\nu=S_\nu$ at leaves, and at an internal node let $L_\nu$ be the union of $S_\nu$ and the lifted lists $L_{\nu'}$ of all $n^2$ children (inserting each child's mask pins and restoration values). Inductively $|L_\nu|\le n^2(1+n^2+\cdots+n^{2D_*})\le 2n^{2(D_*+1)}$. Since $b\le N/n^{2D_*+4}$, $|L_\nu|(H+1)=O(N/n)=o(N)$.
\end{proof}

During the descent in Sections~\ref{sec:elementary} and~\ref{sec:cappello}, we maintain a current node $\nu$ of the tree together with a circuit accepting all projections of $L_\nu$ onto the currently live $w=\Omega(N)$ coordinates and no word outside the projected catalog of size at most $2^H$. When we project out constant private sums, we project $L_\nu$, $S_\nu$, and all child lists onto the remaining coordinates without changing $\nu$ (which preserves all marginals of $S_\nu$ and of the $n^2$ mask prefixes). When we apply a mask prefix $A$ from $\nu$'s $n^2$ children, we restrict the circuit by $A$'s pins and by the still-live restoration coordinates of the child $\nu'$: by Proposition~\ref{prop:tree}(iii), the restricted circuit accepts the projected list $L_{\nu'}$, stays inside the catalog, and increases gate-to-width ratio by at most $o(1)$ from the $o(t_{\mathrm{ind}})$ restoration coordinates.

\step{Remark (stronger tail at $a\ge(3+\eta)n$).}
If $a\ge(3+\eta)n$ for a fixed $\eta>0$, one may replace Lemma~\ref{lem:law} by the shared-address code construction using the linear codes $E_m$ of~\cite[Section~4.1]{Dense} (length $64m$, minimum weight $8m$, intersecting supports, $O(m)$ \XOR{} gates): a single deterministic address preparation of cost $(3+\eta/2)n$ shared across all $J$ layers allows $t_{\mathrm{ind}}=\floor{c_0 a/\log a}$ with total variation error $2^{-3t_{\mathrm{ind}}}$ per layer. Proposition~\ref{prop:tree} then applies verbatim with $p=o(a/\log a)$, upgrading the probability bound in Theorem~\ref{th:2143} (and Section~\ref{sec:elementary}) from $\alpha-R_n^{-c}$ to $\alpha-2^{-c_\eta a/\log a}$.

\section{An elementary \texorpdfstring{$21/10\,N$}{21/10 N} bound via shifted local records}\label{sec:elementary}

Before proving the sharper $2.143N$ bound in Section~\ref{sec:cappello}, we give a self-contained elementary proof of every coefficient $\lambda<21/10$ that requires no computer-checked certificate.

\subsection{A varying-coordinate bound and read-once affine covers}\label{sec:elem-cover}
We begin with a size bound for circuits accepting a list that varies in every coordinate.

\begin{lemma}[Varying-coordinate bound]\label{lem:vary}
Let a $\B$-circuit on $w$ bits accept a nonempty list $M$ and at most $2^H$ words in total. If every coordinate takes both values on $M$, then its size $s$ satisfies
\[
  s\ge 2w-1-2(|M|+1)H.
\]
\end{lemma}
\begin{proof}
Trim dead gates and eliminate unary gates by free signs. A constant output gives $H\ge w$, and a literal cannot accept $M$. Call a wire \emph{stable} if it is constant on $M$, and \emph{varying} otherwise. Classify gates by the number of stable parents ($0,1,2$): let $(a,c,0)$ count varying gates and $(b,f,e)$ count stable gates. Every stable gate except the output feeds some argument slot, so $b+e+f-1\le c+2e+f$ and $s\ge a+2b-1$.

Fix all stable wires to their values on $M$. Each varying gate with one stable parent becomes a signed copy of its varying parent; each stable gate with a stable parent automatically yields its required value (as any varying parent takes both values on $M$). Propagating copies yields $w+a$ variables, $a$ equations $z=g(x,y)$, and $b$ tests $g(x,y)=c_0$, with total occurrence count $3a+2b$ (with multiplicity) and at most $2^H$ solutions, on which $M$ varies in every variable. Repeatedly delete any variable occurring once as a left-hand side or as an operand of an \XOR{} constraint, together with its constraint (every reduced solution extends uniquely). Let $v$ variables and $r$ occurrences remain.

At most $H$ variables are absent (freely flippable). Any remaining single-occurrence variable enters a signed \AND{}, whose other argument varies on $M$ and thus blocks the gate on some entry of $M$. At a fixed entry of $M$, choosing at most one blocked single-occurrence variable per constraint yields a set whose arbitrary subsets can be flipped, so at most $H$ constraints admit one; each has at most two such variables, giving at most $2|M|H$ single-occurrence variables altogether. Hence $2v\le r+2(|M|+1)H$. Restoring deleted constraints adds $1$ to $v$ and at least $2$ to $r$, so $2(w+a)\le 3a+2b+2(|M|+1)H$, which with $s\ge a+2b-1$ proves the lemma.
\end{proof}

A \emph{flat} is a nonempty affine subspace over $\F$. The cost of a family of flats is $\sum_V 4^{\operatorname{codim} V}$. An \emph{affine cover} of a function covers its domain by flats on each of which the function is affine; a \emph{fiber cover} for $i\in\{0,1\}$ has union exactly $f^{-1}(i)$.

\begin{lemma}[Read-once affine covers]\label{lem:cover}
Consider a read-once formula of essential signed \AND{} and \XOR{} gates with $r$ leaves, of which $t$ directly enter an \XOR{}. Put $B=2^{2r-t}$. Each fiber has a cover of cost at most $B$, and the function has an affine cover of cost at most $B/2$, and at most $B/4$ if it is a leaf or ends in an \XOR{}.
\end{lemma}
\begin{proof}
Induct on $r$, noting $B\ge4$. For a leaf ($r=1,t=0,B=4$), the whole domain costs $1=B/4$ and each fiber costs $4=B$.

At an \XOR{} gate with child budgets $B_1,B_2$ and leaf indicators $a_1,a_2\in\{0,1\}$, we have $B=B_1B_2/2^{a_1+a_2}$. Products of the children's affine covers form an affine cover of cost at most $(B_1/2^{1+a_1})(B_2/2^{1+a_2})=B/4$. Imposing one linear equation multiplies cost by at most $4$, giving fibers of cost at most $B$.

At an \AND{} gate $f\land g$ ($B=B_fB_g$), products of $1$-fibers cover $1$ at cost at most $B$; cylinders over the two $0$-fibers cover the blocking fiber $0$ at cost at most $B_f+B_g\le B/2$ (since $B_f,B_g\ge4$). Maintain inductively that the affine cover of an \AND{} root contains a flat where it equals its blocking output (of codimension $\ge1$ by nonconstancy). Start the affine cover with $(f=0)\times\mathrm{dom}(g)$ (cost $\le B_f\le B/4$, supplying the blocking flat) and cover the rest by products of $(f=1)$ with affine flats of $g$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item If one child is a leaf or ends in \XOR{}, take it as $g$: the second part costs at most $B_f(B_g/4)=B/4$.
\item Else if one child has blocking output $1$ as presented to the gate, take it as $f$: its $1$-fiber costs at most $B_f/2$, so the second part costs at most $(B_f/2)(B_g/2)=B/4$.
\item Otherwise both children are \AND{} gates with blocking output $0$. Pick a flat $V$ in the affine cover of $g$ where $g=0$, of cost $z\ge4$. On $V$ leave $f$ unrestricted; total cost is at most $B_f+z+B_f(B_g/2-z)=B/2+B_f-(B_f-1)z\le B/2$.\qedhere
\end{enumerate}
\end{proof}

\begin{corollary}\label{cor:constants}
In a read-once formula with $r$ variable leaves, $b$ constant leaves, $t$ variable leaves entering an \XOR{}, and $a$ \XOR{} gates joining a variable leaf with a constant leaf, each fiber has a cover of cost at most $2^{2r-t+(b+a)/2}$.
\end{corollary}
\begin{proof}
Propagate constants, leaving $r'$ surviving variables of which $t'$ enter an \XOR{}. Discarded variables lose at most $r-r'$ occurrences in $t$. Whenever a surviving variable loses its original \XOR{}, the other child subtree of that \XOR{} became constant. These constant subtrees are pairwise disjoint (if one contained another, its surviving variable would have been discarded) and contain only constants or discarded variables. Each single-leaf subtree is a constant leaf forming an $a$-gate (pay $1/2$ each from $b$ and $a$); each larger subtree has at least two leaves from $b$ or discarded variables (pay $1/2$ from two of them). Thus $t-t'\le\tfrac32(r-r')+(b+a)/2$, so $2r'-t'\le 2r-t+(b+a)/2$. Apply Lemma~\ref{lem:cover}.
\end{proof}

\subsection{Shifted local records and the \texorpdfstring{$21/10$}{21/10} gate census}\label{sec:shifted}
Call primary inputs \emph{raw}. In a trimmed circuit of $s$ essential binary gates with distinct operands and gate output, let $L$ count raw operand slots, $P_{\mathrm{nl}}$ count raw operand slots at nonlinear gates, and $K$ count excess fan-out over nonoutput gates, so $L+K=s+1$.

\begin{lemma}[Shifted-record estimate]\label{lem:suffix}
Suppose such a circuit on $w\to\infty$ bits has $s=O(w)$ and accepts at most $2^H$ words, including a nonempty sample $S$ whose marginals on every fixed number of raw bits tend to uniform, uniformly over the choice of bits. Then
\[
  3(w-H)\le s+P_{\mathrm{nl}}+\tfrac52 K+o(w).
\]
\end{lemma}
\begin{proof}
Give every raw slot a separate formal leaf and choose one outgoing edge per nonoutput gate to form a tree toward the output ($K$ non-tree edges). Fix an integer $m\ge2$ and close a piece bottom-up whenever the connected remainder reaches $m$ nodes (gates plus attached formal leaves, keeping leaves with their reader). Each piece has at most $2m-1$ nodes, and the number of cut tree edges is $c\le(s+L)/m$. For each of the $K$ non-tree edges and $c$ cut edges, record one bit at the source and a copy at the reader, plus the final output; the per-piece bit counts $r_\pi$ satisfy $\sum_\pi r_\pi=2(K+c)+1$. Mark every recorded source and cut the tree just above each mark, splitting the circuit into read-once formulas on disjoint formal leaves (Figure~\ref{fig:records}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.95cm,>=Stealth,font=\small,
    gate/.style={draw=muted,fill=white,rounded corners=2pt,minimum height=6mm,inner xsep=6pt},
    edge/.style={->,draw=muted,line width=.65pt},
    rec/.style={->,draw=accent,line width=.9pt},
    lab/.style={text=link,font=\small\sffamily\bfseries}]
  \fill[black!4,rounded corners=3pt] (0,-.65) rectangle (13.6,.65);
  \fill[accent!8,rounded corners=3pt] (2.0,1.05) rectangle (8.7,2.05);
  \node[lab] at (.42,0) {$P$};
  \node[lab] at (2.42,1.55) {$Q$};
  \node (a) at (1.25,.32) {$a$};
  \node (b) at (1.25,-.32) {$b$};
  \node (c) at (3.35,1.55) {$c$};
  \node (d) at (10.1,-.32) {$d$};
  \node[gate] (t) at (3.45,0) {$t=A(a,b)$};
  \node[gate] (u) at (6.2,1.55) {$u=B(t,c)$};
  \node[gate] (v) at (8.5,.1) {$v=C(t,u)$};
  \node[gate] (o) at (12.1,.05) {$E(v,d)$};
  \draw[edge] (a)--(t.west);
  \draw[edge] (b)--(t.west);
  \draw[edge] (t)--(v);
  \draw[edge] (v)--(o);
  \draw[edge] (d)--(o.west);
  \draw[edge] (c)--(u);
  \draw[rec,dashed] (t.north east)--(u.south west);
  \draw[rec] (u.south east)--(v.north west);
\end{tikzpicture}
\caption{Partition with one tree cut (solid colored arrow) and one non-tree edge (dashed). In $P$ both arguments of $C$ become recorded constants; in $Q$ the argument $t$ of $B$ becomes a constant.}\label{fig:records}
\end{figure}

Normally, record a marked gate's value and substitute it as a constant at its reads. Make an exception at every gate $S$ with \emph{exact} fan-out $2$, both reads being \XOR{} gates with raw other operands: call $S$ \emph{shifted} and write its readers as $W=S\xor y$ and $V=S\xor x$ (up to signs). Decide all shifted sources from the original graph, append their record equations $z=S\xor y$ to their own formulas (adding a fresh formal leaf for $y$), and then choose which reader is $V$ so that if either reader has an \XOR{} parent in its formula (including its own appended \XOR{} if it is itself shifted), that reader is $V$. At the readers replace the gates by $W=z$ (a constant) and $V=z\xor(x\xor y)$ (one formal leaf carrying an affine expression on two raw bits), deleting the original leaves $x,y$. Every replaced reader has just one gate operand, so replacements across nested shifted sources are compatible.

Charge each modified formula using Corollary~\ref{cor:constants}: $2$ per variable leaf ($1$ if it enters an \XOR{}), $1/2$ per constant leaf, and an extra $1/2$ for each \XOR{} with one constant and one variable leaf---assigned to the constant if the variable is raw (including appended $y$) and to the variable if it is a replacement $V$. Let $p_\pi$ be the resulting sum in piece $\pi$. Starting from the original raw-slot cost $L+P_{\mathrm{nl}}$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item An unshifted marked source of fan-out $1$ (at most $c$ of them) adds a constant of cost at most $1$.
\item An unshifted source of fan-out $d\ge3$ adds at most $d\le\tfrac32(d-1)$. For $d=2$, at most one constant costs more than $1/2$ (otherwise both readers were original sums with raw bits, making the source shifted; a replacement $V$ pays its own extra $1/2$, and an appended \XOR{} can receive a constant only from a replaced reader $W$).
\item A shifted source removes two raw \XOR{} slots ($-2$), adds one appended $y$ ($+1$), and adds $W$ and $V$: if $V$ enters an \XOR{}, $W\le1$ and $V\le3/2$; otherwise neither replacement enters an \XOR{}, so $W=1/2$ and $V=2$. In both cases the net change is at most $-2+1+5/2=3/2$.
\end{enumerate}
Hence $\sum_\pi p_\pi\le L+P_{\mathrm{nl}}+\tfrac32 K+c$.

Applying Corollary~\ref{cor:constants} to each modified formula and pulling back to the $w$ raw bits (an affine map never raises codimension) gives a family of raw flats per piece satisfying $\sum_{\mathrm{records}}\sum_V 4^{\operatorname{codim} V}\le 2^{r_\pi+p_\pi}$. Each original node supplies at most one variable leaf (depending on $\le2$ raw bits) and one appended leaf, so every piece's flats depend on at most $8m$ raw bits. For any $x\in S$, picking a flat of codimension $d_\pi(x)$ containing $x$ under its true record yields an accepted intersection (by topological induction over original gates, recovering shifted gates via $S\xor y=z$), so $w-H\le\sum_\pi d_\pi(x)$. By local uniformity of $S$ on $8m$ bits,
\[
  \E_{x\in S} 8^{d_\pi(x)}\le (1+o(1))2^{r_\pi+p_\pi},
  \qquad
  3\E d_\pi(x)\le r_\pi+p_\pi+o(1).
\]
Summing over all $O(w)$ pieces and substituting $L=s+1-K$ gives $3(w-H)\le s+P_{\mathrm{nl}}+\tfrac52 K+2+3c+o(w)$. Dividing by $w$, taking $\limsup_{w\to\infty}$, and then letting $m\to\infty$ yields the lemma.
\end{proof}

\subsection{Gate census, two restrictions, and the \texorpdfstring{$21/10$}{21/10} bound}\label{sec:elem-descent}
Fix $2<\lambda<\lambda'<21/10$. At a node $\nu$ of Proposition~\ref{prop:tree} with $w=\Omega(N)$ live rows, current size at most $\lambda' w$, projected list $M=L_\nu$, and distinguished sample $S=S_\nu$, minimize lexicographically $(s,\ \text{number of gates varying on }M,\ K,\ I)$, where $I$ sums topological indices of gate operand sources (raw inputs have index $0$). As usual, no two gates reading the same raw input can feed each other (merging $Q(x,g(x,Z))$ into $Q'(x,Z)$ reduces $s$ or $I$ without increasing varying gates or $K$).

Call a raw input \emph{private} if it has fan-out $1$, and let $V_\oplus,T_\oplus$ count private \XOR{} gates that vary and that are constant on $M$, respectively.
\begin{itemize}
\item In each private nonlinear gate (say reading private $x$ and $S_0$), $S_0$ must block the gate on some word of $M$ (else bypassing the gate by a literal of $x$ and conjoining a final output guard testing $S_0$ reduces the number of varying gates). At each word of $M$, at most $H$ blocked gates can be toggled independently, giving at most $2|M|H$ private nonlinear slots.
\item In each of the $V_\oplus$ varying private \XOR{} gates, replacing one chosen private input by the gate's value is a triangular bijection deleting $V_\oplus$ gates; Lemma~\ref{lem:vary} yields $V_\oplus\le s-2w+o(w)$. At most $H$ inputs are unused and at most $H$ sums have two private inputs, so $2w\le L+V_\oplus+T_\oplus+2|M|H+3H$, giving $K+4w\le 2s+T_\oplus+o(w)$.
\end{itemize}
Adding $\tfrac92$ times this inequality to Lemma~\ref{lem:suffix} gives
\begin{equation}\label{eq:margin21}
  21w\le 10s+\tfrac92 T_\oplus+P_{\mathrm{nl}}-2K+o(w),
  \qquad
  \tfrac92 T_\oplus+P_{\mathrm{nl}}-2K\ge\eta w,
\end{equation}
where $\eta=\tfrac12(21-10\lambda')>0$.

\step{Move 1: projecting constant private sums ($T_\oplus\ge\eta w/12$).}
Each constant private sum $g=x_g\xor S_g\xor c_g$ ($g|_M=b_g$) has a computed $S_g$ varying on $M$, cannot be the output ($H=o(w)$), has a unique reader $q_g$ (else substituting $b_g$ at $\ge2$ readers and adding one output guard reduces $s$), and is the unique reader of $S_g$ (otherwise replacing extra reads of $S_g$ by $x_g\xor c_g\xor b_g$, bypassing $q_g$, and guarding $g=b_g$ at the output strictly reduces $s$, varying gates, or $K=s+1-L$). Directing $g\to g'$ when $q_g=S_{g'}$ gives an acyclic out-degree-$\le1$ graph; 2-coloring and truncating yields a class of $v\in[\eta w/25,w/2]$ sums whose sets $\{g\}$, $\{S_g\}$, $\{q_g\}$ are pairwise disjoint. Forgetting $x_g$, substituting $g=b_g$, and deleting $g,S_g$ turns at least $v/2$ distinct readers $q_g$ unary or constant, leaving $w'=w-v\ge w/2$ and $s'\le s-5v/2$. Every residual accepted word lifts uniquely in gate order, preserving the catalog and projected $M$, and reducing $s/w$ by at least $(5/2-\lambda')\eta/25$.

\step{Move 2: pinning with one mask ($T_\oplus<\eta w/12$).}
Then~\eqref{eq:margin21} gives $P_{\mathrm{nl}}/2-K\ge\eta w/8$. Choose $h_{\mathrm{pin}}$ with $\theta=2^{-h_{\mathrm{pin}}}<\eta/1024$. For each forcing literal $(x,b_0)$, the set $\mathcal G$ of nonoutput nonlinear gates reading $x$ forced to a constant by $x=b_0$ has no internal edges and no reader reading $x$; by Hall's theorem and size minimality ($|N(U)|\ge|U|$, since deleting $U$ and simulating each reader in $N(U)$ costs at most $|N(U)|$ extra gates), each gate in $\mathcal G$ matches a distinct immediate reader. Under a uniform mask from Proposition~\ref{prop:tree}(ii), direct pins delete at least $\theta L-s\theta^2-o(w)$ gates in expectation, and forced matched readers (whose own raw input, if any, is unpinned) add at least $(P_{\mathrm{nl}}-2)\theta(1-\theta)/2-6s\theta^2/4-o(w)$ extra deletions (each reader receives at most $4$ claims, with at most $6$ distinct-row pairs). With $\rho=s/w<3$, $\E(s'-\rho w')\le -\theta(P_{\mathrm{nl}}/2-K)+11\theta^2 w+o(w)$. By Markov's inequality on pinned pairs, $\Pr[w'<w/2]\le 4\theta^2+o(1)$, costing at most $12\theta^2 w+o(w)$ when dropped; hence $\E[(s'-\rho w')\mathbf 1_{w'\ge w/2}]\le(-\theta\eta/8+23\theta^2)w+o(w)<-\theta\eta w/16$. Thus some retained mask prefix gives $w'\ge w/2$ and $s'/w'\le\rho-\theta\eta/32$.

\step{Iteration.}
Set $\xi=\min\{(5/2-\lambda')\eta/25,\theta\eta/32\}$ and $D_*>\ceil{6/\xi}$. Starting from ratio at most $\lambda$, each of $D_*$ rounds lowers $s/w$ by at least $\xi/2$ (absorbing $o(1)$ from restoration) while keeping $w\ge 2^{-D_*}N-o(N)$, yielding negative size---a contradiction. This proves the elementary $21/10\,N$ case of Theorem~\ref{th:2143}.

\section{Reaching \texorpdfstring{$2.143N$}{2.143N} via weighted gates and repeated reads}\label{sec:cappello}

To prove Theorem~\ref{th:2143} up to $61849/28860\approx2.143070$, we refine the gate count in three ways on top of Cappello's pivoting and fractional affine-cover framework~\cite{Cap}: (i)~we discount nonlinear gates by a weight $d=43/639$ so that deletions at pinned nonlinear inputs earn extra credit; (ii)~we tighten the fractional cover exponent from $\tau=8$ to $\tau=83/10$; and (iii)~we analyze mixed pivoted coordinates read exactly twice in \AND{} gates by splitting them into isolated and paired classes $I_0,I_1$.

\subsection{Weighted minimization and the credit lemma}\label{sec:wmin}
Fix $2<\lambda<61849/28860$ and set
\[
  d=\frac{43}{639}, \qquad \Phi=s-dh, \qquad \Psi=\Phi+dw=s-d(h-w),
\]
where $s$ is the number of gates and $h$ is the number of nonlinear (\AND{} up to signs) gates on $w$ live inputs. Thus \XOR{} costs $1$ and \AND{} costs $1-d$.

At any stage of the tree of Proposition~\ref{prop:tree} (with projected list $L=L_\nu$ of length $m=|L_\nu|$, distinguished sample $S_\nu\subseteq L$, and catalog size $\le 2^H$, so $m(H+1)=o(w)$), starting from an accepted point and imposing at most one linear equation per \AND{} gate to keep all wires affine, plus one for the output, produces an accepted flat of codimension at most $h+1$. Hence
\begin{equation}\label{eq:hlower}
  h\ge w-H-1.
\end{equation}
In particular, $\Psi\le s+d(H+1)$ initially, and $\Psi/w\le\lambda+o(1)$ forces $s/w\le(\lambda-d)/(1-d)+o(1)<3$.

Among all live circuits accepting $L$ within the catalog, minimize lexicographically: (1)~$\Phi$, (2)~$s$, (3)~number of gates varying on $L$, (4)~number of internal (non-raw) operand pins, and (5)~sum of topological source indices (raw inputs numbered $0$). Call a wire \emph{fixed} if it is constant on $L$.

\begin{lemma}[Weighted structural normal form]\label{lem:wmin}
In a $\Phi$-minimizing circuit:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every gate with a fixed operand is fixed.
\item If a nonoutput fixed parity $g=r\xor S_0\xor c$ reads a raw input $r$ (not necessarily private) and a computed wire $S_0$, then $g$ is the unique reader of $S_0$.
\item No gate reads both a raw input $r$ and the output of a gate reading $r$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(i), substitute the fixed bit, bypass the resulting unary gate (saving $\ge1-d$), and append an \AND{} guard at the output (cost $1-d$); $\Phi$ and $s$ do not grow, while the number of varying gates drops if the removed gate varied.

For~(ii), suppose another gate reads $S_0$. Replace one such read by the signed raw input $r$ matching $S_0$ when $g$ takes its fixed value; this saves one internal pin without altering $S_0$ or $g$. Bypass one reader $q$ of $g$ (fixed by~(i)) using $g$'s constant value and append a fixed \AND{} guard checking $g$ at the output (cost $1-d\le\mathrm{cost}(q)$). Neither $\Phi$, $s$, nor the varying-gate count can grow. If $q$ becomes constant, either another gate simplifies (lowering $\Phi$) or $q$ was the output (contradicting $H=o(w)$). Otherwise $q$ becomes unary passing its other operand $u$. If $u$ is internal, deleting $q$ frees $2$ internal pins and the new guard adds at most $2$, for a net internal-pin change of at most $-1$. If $u$ is raw, deleting $q$ frees $1$ internal pin and either converts at least one downstream read of $q$ into a raw pin (net $\le-1$) or, if $q$ was the output, makes one operand of the new guard raw (net $-1$). Thus the fourth criterion strictly drops.

For~(iii), replacing $Q(r,P(r,z))$ by a single gate $Q'(r,z)$ cannot increase $\Phi$: if $Q$ is nonlinear, some row of $Q(r,\cdot)$ is constant, so $Q'$ is nonlinear or degenerate (cost $\le1-d$); if $Q$ is \XOR{}, any replacement costs $\le1$. Size, pins, or source-index sum strictly drops.
\end{proof}

We next recall the local credit bound of Cappello~\cite[Lemma~4]{Cap}, proved directly so Section~\ref{sec:cappello} is self-contained. Consider any live circuit (not necessarily minimal) on $w$ raw inputs with $s_0$ gates, distinct operands at each gate, accepted list $L$ of length $m$ varying in every raw input, fixed output gate, every varying gate having two varying operands, and at most $2^H$ accepted words. Assign a variable to every raw input and gate, pin each fixed gate by a $2$-position relation $(g,g)$, and substitute fixed variables into every gate equation (retaining input--input--output order and discarding relations of fewer than $2$ positions, which hold identically by variation on $L$). Each nonoutput fixed gate adds $2$ pin positions and removes at least $2$ operand/output occurrences, while the fixed output adds at most $1$; hence total relation positions satisfy $P_c\le 3s_0+1$. Call a relation \emph{removable} if some degree-$1$ variable solves it uniquely for all values of its other variables. Call a variable \emph{credited} if it is incident to a ternary relation and has either degree $1$, or degree $2$ with its second incidence in a removable binary relation.

\begin{lemma}[Local credit bound {\cite[Lemma~4]{Cap}}]\label{lem:credit}
In such a circuit, the number $C_*$ of credited variables satisfies $2w+C_*\le s_0+1+4mH$. Moreover, at most $2mH$ variables belong to the union of the $2m$ groups formed, for each entry of $L$ and each of the first two relation positions, by all variables occurring only in that position and individually flippable there in every incident relation (including unused variables in every group).
\end{lemma}
\begin{proof}
Variables in one group can be flipped simultaneously without violating any relation, so each group has size at most $H$. For the first bound, charge $4m$ to an unused variable, $3$ to a credited variable, and $2$ otherwise. We show $\sum\mathrm{charge}(v)\le P_c+4mH$ by induction on the number of relations (keeping the $w+s_0$ variables fixed). If no relation is removable, then $\deg(v)+2\cdot(\text{group count of }v)$ pays for every variable (unused gets $4m$; degree $1$ cannot solve its relation, hence is flippable in one of the first two positions at some entry of $L$ and gets $\ge3$; degree $2$ is not credited and gets $2$). Summing yields at most $P_c+4mH$.

Otherwise delete a removable binary relation if one exists, else a removable ternary relation (arity $a\in\{2,3\}$), solved by a degree-$1$ variable $u$. The reduced system has at most $2^{H+1}$ solutions (fixing $u$ recovers the old bound $2^H$). Before deletion, $u$ had charge $a$; afterward it is unused and has charge $4m$, gaining $4m-a$. No other variable loses charge (for $a=2$, any affected credited variable keeps its ternary incidence and drops to degree $1$; for $a=3$, no removable binary relation existed, so affected credited variables become unused). Inducting with $P_c-a$ and $H+1$ gives $\sum\mathrm{charge}_{\mathrm{old}}+(4m-a)\le (P_c-a)+4m(H+1)$, proving the claim since $\sum\mathrm{charge}\ge 2(w+s_0)+C_*$ and $P_c\le 3s_0+1$.
\end{proof}

\subsection{Pivoting private inputs and double \AND{} reads}\label{sec:pivot}
In the $\Phi$-minimizing circuit $C$, let $P$ count raw pins, $R$ count raw pins at nonlinear gates, $K$ count excess gate fan-out (so $P+K=s+1$), $F$ and $A$ count \XOR{} gates with two and zero raw operands respectively, and $u=s-F$. Summing contributions to $u+A+h+P=2s+R$ gives
\begin{equation}\label{eq:id2}
  u+A+h=s+K+R-1.
\end{equation}
Let $T$ count private raw inputs read by a fixed parity. (Such a parity cannot read two raw inputs by local uniformity, nor be the output since $H=o(w)$, so its second operand is computed and read only there by Lemma~\ref{lem:wmin}(ii).)

In every varying parity reading a private raw input, choose one such input as its \emph{pivot}. Let $f$ count chosen direct (two-raw-input) parities, $\ell$ count mixed (one-raw, one-computed) parities, and $V=f+\ell$. Replacing each pivot coordinate by the value of its chosen parity is a triangular bijection of $\F^w$. Delete the $V$ chosen parities and prune $d_0$ dead gates, obtaining a circuit $C'$ with $s'=s-V-d_0$ gates, excess fan-out $K'$, parameters $u',A'$, and at most $2^H$ accepted words. In $C'$, let $W$ count degree-$1$ nonpivot coordinates, $U$ count degree-$1$ pivots whose reader is not a fixed parity, $R_f,R_\ell$ count live pin counts of direct and mixed pivots, and $Y$ count pivot pins at parity gates.

\begin{lemma}[Two-network inequalities {\cite[Lemma~6]{Cap}}]\label{lem:pivot}
The circuits $C$ and $C'$ satisfy
\begin{align}
  K+2w &\le s+V+T+1+6mH, \label{eq:p4}\\
  V+d_0+W+U+2w &\le s+3+6mH+H, \label{eq:p5}\\
  K'+R_f+R_\ell+2w+d_0 &\le s+V+W+1+4mH, \label{eq:p6}\\
  K'+R_f+R_\ell &\le K+f+d_0, \label{eq:p7}\\
  u'+A'+Y+\ell &\le u+A. \label{eq:p8}
\end{align}
\end{lemma}
\begin{proof}
For~\eqref{eq:p4}, count two pins per raw input of $C$: unused inputs and private nonlinear inputs belong to the groups of Lemma~\ref{lem:credit} ($\le 4mH$ missing pins), missing parity pins cost at most $T+V$ plus unchosen private partners of direct pivots (unused in $C'$, costing $\le 2mH$); substitute $P=s+1-K$. For~\eqref{eq:p5}, apply Lemma~\ref{lem:credit} to $C'$: each of the $W+U$ private inputs either feeds a varying gate (credited), feeds a fixed nonlinear gate ($\le 2mH$), feeds the output gate ($\le2$), or is a nonpivot $t$ at a nonoutput fixed parity $g=t\xor S_0\xor c$. By Lemma~\ref{lem:wmin}(ii) in $C$, $g$ was the unique reader of $S_0$; if $S_0$ remains computed in $C'$ it receives a credit via the removable binary relation $g$ (distinct from raw credits), and if $S_0$ became a pivot then flipping $\{t,S_0\}$ together preserves $C'$ (at most $H$ disjoint pairs). Thus $W+U\le C_*+2mH+H+2$, giving~\eqref{eq:p5}. For~\eqref{eq:p6}, the $w-V$ nonpivots have at least $2(w-V)-W-4mH$ pins in $C'$; add $R_f+R_\ell$ and use $P'=s'+1-K'$. For~\eqref{eq:p7}, the $s+K-1$ old internal pins split into $s'+K'-1$ surviving internal pins, $R_f+R_\ell$ converted pins, and at least $\ell$ internal pins entering deleted mixed parities. For~\eqref{eq:p8}, each nonlinear gate contributes $1$ to $u+A$ and each parity contributes $2$ minus its raw pin count; each converted pin at a surviving parity and each deleted mixed parity saves $1$.
\end{proof}

Now consider the mixed pivots (counted by $\ell$) that in $C'$ have \emph{exact degree $2$, both reads at \AND{} gates}. Partition them into two disjoint sets:
\begin{itemize}
\item $I_1$ ($|I_1|=v$): those sharing at least one \AND{} gate with another selected mixed pivot;
\item $I_0$ ($|I_0|=j$): all remaining selected mixed pivots.
\end{itemize}

\begin{lemma}[Isolated double-\AND{} bound]\label{lem:I0}
$j\le h-w+H+1$.
\end{lemma}
\begin{proof}
Let $h'\le h$ be the number of \AND{} gates in $C'$. Pick an accepted point $y^*$ of $C'$ and fix all $j$ coordinates of $I_0$ to their values at $y^*$. Because no gate reads the same coordinate twice and no two coordinates of $I_0$ share a gate, exactly $2j$ distinct \AND{} gates become unary or constant. Walk through the remaining $h'-2j$ \AND{} gates in topological order, imposing at most one linear equation per gate to keep all wires affine, plus one for the output. The resulting accepted flat has codimension at most $j+(h'-2j)+1\le h-j+1$, whence $w-(h-j+1)\le H$.
\end{proof}

\subsection{Fractional affine covers at \texorpdfstring{$\tau=83/10$}{tau=83/10} and paired double \AND{} reads}\label{sec:frac}
For a set of formal bit strings, a \emph{fractional affine cover} assigns nonnegative weights $w_V$ to contained flats $V$ with $\sum_{V\ni x}w_V\ge1$ for every point $x$, at cost $\sum_V w_V z^{\dim V}$. Set $\tau=83/10$, $\mu_{\mathrm{cov}}=200+\tau=2083/10$, and
\[
  z=2^{-\tau/200}, \qquad \sigma=2^{85/200}, \qquad \nu=z\sigma=2^{(85-\tau)/200}, \qquad c=1/\nu, \qquad r=1/\sigma=zc.
\]

\begin{lemma}[Revised fractional affine-cover bound]\label{lem:frac-cover}
For every read-once signed \AND{}/\XOR{} formula on $t$ distinct formal leaf occurrences with $a$ \XOR{} nodes having two internal children, each output fiber has a fractional affine cover of cost at most $\nu^t\sigma^a$, and the graph (including the output bit) has one of cost at most $\nu^{t+1}\sigma^a$.
\end{lemma}
\begin{proof}
Follow Cappello's recurrence~\cite[Lemma~7]{Cap} with our sharper parameter $\tau=83/10$. Normalizing fiber costs by $\nu^t\sigma^a$ and graph cost by $\nu^{t+1}\sigma^a$, a literal has normalized bounds $(c,c,zc^2)$ and one-density $1/2$; negation swaps fibers and complements density. For children of leaf counts $i\le j$ with normalized bounds $(a_0,a_1,f)$ and $(b_0,b_1,g)$ and densities $p_0,p_1$:
\begin{itemize}
\item For \AND{}, the $1$-fiber has bound $a_1b_1$; the graph has bound $\min\{cr^j a_0+a_1g,\ cr^i b_0+b_1f\}$; and the $0$-fiber has bound $r^j a_0+r^i b_0$ when $i\ge2$, or $rb_0+cr^j p_1$ when $i=1$ (by averaging all translations of the $0$-flats of the second child onto the literal-$0$ slice, covering weight $\ge 1-p_1$, and adding the full slice with weight $p_1$).
\item For \XOR{}, when $i=1$ the bounds are $(g,g,rg)$; when $i,j\ge2$ they are $(\min\{\nu fg,r(a_0b_0+a_1b_1)\},\ \min\{\nu fg,r(a_0b_1+a_1b_0)\},\ zfg)$.
\end{itemize}
Appendix~\ref{app:cert} gives the complete 87-row induction certificate in units of $10^{-5}$ (leaf count capped at $7$ in decreasing powers of $r$, exact one-density for $i\le4$ and upper bound $1$ for $i\ge5$) verified with exact rational arithmetic using the componentwise upper bounds $(c,r,z,\nu)\le(766576,744839,971645,1304503)/10^6$: all $87$ negations and $2\cdot 87^2=15\,138$ ordered binary operations are dominated by rows of the table.
\end{proof}

Now let $g$ count fixed parities in $C'$ that read at least one private (degree-$1$) mixed pivot, and let $p$ count \AND{} gates in $C'$ with \emph{two} operands from $I_1$. Since every coordinate of $I_1$ enters at least one such gate, $p\ge v/2$, and the total number of \AND{} gates reading $I_1$ is $2v-p$.

\begin{lemma}[Modified local-record estimate for $I_1$]\label{lem:I1}
With $\mu_{\mathrm{cov}}=2083/10$,
\begin{equation}\label{eq:I1}
  \mu_{\mathrm{cov}} w+(285-\mu_{\mathrm{cov}})g+(270-\mu_{\mathrm{cov}})v
  \le 85(u'+A')+315K'+200R_\ell+o(w).
\end{equation}
\end{lemma}
\begin{proof}
Modify $C'$ into $C'_g$ by replacing each of the $g$ fixed parities (guards) by its constant value on $L$, keeping all $w$ variables; restoring one chosen private mixed pivot per guard in topological order makes the repair injective, so $C'_g$ has at most $2^{H+g}$ accepted words. Compress every remaining raw--raw parity into one affine label. Since every coordinate of $I_1$ enters only \AND{} gates, none of its $2v$ occurrences is touched by the $g$ guards or raw--raw compression.

Expand one occurrence per gate of $C'_g$ in reverse topological order (creating $K'$ references and at most $K'+1$ marks including the output), and cut subtrees whenever open variable slots reach a constant $b_0$, producing $k_0\le(s'+1)/b_0$ cuts and $k_0+1$ pieces of at most $2b_0-2$ slots each. Keeping this fixed partition, extend the local record of each piece as follows:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item At each \AND{} gate with one operand from $I_1$, add $1$ record bit giving that operand's value and substitute that constant in the piece's formula.
\item At each \AND{} gate with two operands from $I_1$, add $1$ record bit giving the gate's output and replace the gate and both operands by that constant (checking consistency with its marked value if the gate is marked).
\end{enumerate}
Every \AND{} gate lives with both its primary leaves in one piece, so the total number of added record bits across all pieces is at most $2v-p$, while $2v$ formal variable slots---all exceptional (mixed)---are removed, and simplifying constants cannot increase the number of \XOR{} gates with two internal children. Hence the total remaining formal slots $t_*$, charged internal \XOR{} nodes $a_*$, and remaining exceptional slots $o_*$ satisfy
\[
  t_*\le u'+1-K'-g-2v, \qquad a_*\le A', \qquad o_*\le R_\ell-g-2v.
\]
Let $r_i^{\mathrm{new}}$ be the extended record length of piece $i$; then $\sum_i(r_i^{\mathrm{new}}+1)\le 2K'+3k_0+2+2v-p$.

In piece $i$, every non-exceptional label pulls back to an affine form on at most $4$ old raw bits, so all non-exceptional labels of piece $i$ depend on at most $8b_0$ old raw bits. For a fixed extended record and a flat $V$ of dimension $d'$ in the fractional cover of Lemma~\ref{lem:frac-cover}, any nonempty preimage in the new coordinates has codimension $q\le t_i-d'$. Intersecting with realizable label vectors and projecting out the $o_i$ exceptional slots gives uniform probability at most $2^{o_i-q}$, and local uniformity of $S_\nu$ on $8b_0$ old bits multiplies this by at most $2$. Since $2^{\mu_{\mathrm{cov}} q/200}2^{-q}=z^{-q}\le z^{d'-t_i}$ and $\nu/z=\sigma=2^{85/200}$, summing over the cover and all $2^{r_i^{\mathrm{new}}}$ records gives, for the least codimension $e_i(x)$ of a flat through $x\in S_\nu$ satisfying $x$'s true extended record,
\[
  \E_{x\in S_\nu} 2^{\mu_{\mathrm{cov}} e_i(x)/200}\le 2^{1+o_i+r_i^{\mathrm{new}}}\sigma^{t_i+a_i}.
\]
Crucially, we do \emph{not} condition on $I_1$ when taking this expectation. Instead, for each $x\in S_\nu$, intersect the minimizing flats across all pieces and \emph{then} intersect with the $v$ coordinate equations fixing all coordinates in $I_1$ to their values at $x$. Every point in the resulting flat agrees with $x$ on $I_1$, so all constants substituted in steps~(1) and~(2) are exact, and topological induction shows every point of the intersection is accepted by $C'_g$. Thus $w-H-g-v\le\sum_i e_i(x)$. Taking logarithms, applying Jensen's inequality, and summing over pieces gives
\[
  \mu_{\mathrm{cov}}(w-H-g-v)\le 85(t_*+a_*)+200(2K'+3k_0+2+o_*+2v-p).
\]
Substituting the bounds on $t_*,a_*,o_*$---where the $v,p$ terms contribute $(-170-400+400)v-200p=-170v-200p\le -270v$ on the right---yields~\eqref{eq:I1} with error $\mu_{\mathrm{cov}} H+600k_0+485$. Letting $n\to\infty$ and then $b_0\to\infty$ makes the error $o(w)$.
\end{proof}

\subsection{Pivot charges, linear combination, and weighted descent}\label{sec:wdescent}

\begin{lemma}[Pivot charges]\label{lem:charge}
With $\mu_{\mathrm{cov}}=2083/10$,
\begin{equation}\label{eq:charge}
\begin{aligned}
  400f+264\ell
  &\le 315R_f+115R_\ell+85Y+264U\\
  &\quad +(285-\mu_{\mathrm{cov}})g+(270-\mu_{\mathrm{cov}})v+34j+800mH+264H.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Note $285-\mu_{\mathrm{cov}}=76.7$ and $270-\mu_{\mathrm{cov}}=61.7$. Check each pivot by type and degree in $C'$:
\begin{itemize}
\item Degree $0$: at most $2mH$ pivots altogether by Lemma~\ref{lem:credit}, paid by $400\cdot 2mH=800mH$.
\item Direct pivot (demand $400$): degree $\ge2$ pays $\ge630$; degree $1$ at a fixed parity pays $315+85=400$; degree $1$ elsewhere pays $315+264=579$ via $U$.
\item Mixed pivot (demand $264$): degree $\ge3$ pays $\ge345$; degree $2$ with at least one parity reader pays $230+85=315$; degree $2$ with both readers \AND{} pays $230+34=264$ (in $I_0$) or $230+61.7=291.7$ (in $I_1$); degree $1$ outside fixed parities pays $115+264=379$ via $U$; degree $1$ at a fixed parity pays $115+85+76.7=276.7$ for one such pivot at that guard.
\end{itemize}
Finally, a fixed parity with \emph{two} private mixed pivots allows toggling both simultaneously without changing $C'$; such pairs are disjoint, so at most $H$ guards have two, paid by $264H$.
\end{proof}

\step{Combining the inequalities.}
Add~\eqref{eq:id2}, \eqref{eq:p4}, \eqref{eq:p5}, \eqref{eq:p6}, \eqref{eq:p7}, \eqref{eq:p8}, Lemma~\ref{lem:I0}, \eqref{eq:I1}, and~\eqref{eq:charge} with respective multipliers $(85, 349, 264, 264, 51, 85, 34, 1, 1)$ (each oriented as $\mathrm{LHS}\le\mathrm{RHS}$). Using $349V+51f-85\ell=400f+264\ell$, all pivoted quantities cancel and we obtain
\[
  (\mu_{\mathrm{cov}}+1839)w+51(h-w)+477d_0\le 962s+349T+85R-213K+o(w).
\]
Drop $477d_0\ge0$ and define $Z=(1-3d)R-2K+2dh$. For $d=43/639$, exact arithmetic gives $85R-213K=\tfrac{213}{2}Z-\tfrac{43}{3}h$. Substituting $s=\Psi+d(h-w)$ yields
\begin{equation}\label{eq:master}
  A_0 w+E_0(h-w)\le 962\Psi+349T+\tfrac{213}{2}Z+o(w),
\end{equation}
where
\[
  A_0=\mu_{\mathrm{cov}}+1839+\frac{43}{3}=\frac{61849}{30},
  \qquad
  E_0=51+\frac{43}{3}-962d=\frac{382}{639}>0.
\]
Thus the limiting ratio is $A_0/962=61849/28860\approx2.143070$. By~\eqref{eq:hlower}, $E_0(h-w)\ge -o(w)$. For any fixed $\lambda<A_0/962$ (for instance $\lambda=2143/1000$, where $A_0-962\lambda=101/1500$), choose $\eps>0$ with $(349+213/2)\eps<A_0-962\lambda$ (e.g.\ $\eps=10^{-4}$ for $\lambda=2143/1000$) and $\rho=2^{-h_{\mathrm{pin}}}<\eps/240$ (e.g.\ $h_{\mathrm{pin}}=26$, $\rho=2^{-26}$). Whenever $\Psi/w\le\lambda+o(1)$ and $n$ is large,~\eqref{eq:master} forces either $T>\eps w$ or $Z>\eps w$.

\begin{lemma}[Weighted descent]\label{lem:wdescent}
In either case, there is a step keeping $w'\ge w/2$, maintaining the catalog and the continuation-tree invariant, and reducing $\Psi/w$ by at least $\kappa=\rho\eps/4$ (before $o(1)$ restoration).
\end{lemma}
\begin{proof}
\emph{Case 1: $T>\eps w$.} Choose $v=\min(T,\floor{w/2})$ constant private sums. By Lemma~\ref{lem:wmin}(i)--(ii), their computed operands $S_g$ are distinct and read only by their sums, and every reader of a sum is fixed (hence distinct from all varying $S_g$). Substituting constants and deleting the $v$ sums (cost $v$), $v$ computed operands, and at least $v/2$ distinct readers (each costing $\ge1-d$) decreases $\Phi$ by at least $v+\tfrac32(1-d)v$, and $\Psi=\Phi+dw$ by at least $(\tfrac52-\tfrac d2)v$. Since $\tfrac52-\tfrac d2>\lambda+\rho/4$ and $v/w\ge\eps$, the ratio $\Psi/w$ drops by at least $\kappa$. Lifting accepted residual words works in gate order as in Section~\ref{sec:elem-descent}.

\emph{Case 2: $Z>\eps w$.} For each forcing literal $(x,v_0)$, let $\mathcal G$ be the nonoutput nonlinear gates reading $x$ forced to a constant by $x=v_0$. By Lemma~\ref{lem:wmin}(iii), $\mathcal G$ has no internal edges and its readers do not read $x$. Deleting any subset $U\subseteq\mathcal G$ saves $(1-d)|U|$ in $\Phi$, while simulating each reader in $N(U)$ adds at most $1-d$ per reader: for one operand from $U$, recreate that nonlinear gate ($1-d$); for two operands from $U$, keep the reader's gate type on the passing literals and append one nonlinear switch to the constant when $x=v_0$ (net $+1-d$). By $\Phi$-minimality, $|N(U)|\ge|U|$, giving a Hall matching of $\mathcal G$ into distinct immediate readers (including the output wire in at most two groups).

Under a uniform mask prefix from Proposition~\ref{prop:tree}(ii) (pinning probability $\rho=2^{-h_{\mathrm{pin}}}$), let $J'$ count pinned inputs and $Q$ count the $\Phi$-cost of gates deleted directly (sum of costs $P-dR$ before multiplying by $\rho$) or via forced matched readers (at least $R-2$ events, each of cost $\ge1-d$ and probability $\rho/2+o(1)$). Each gate receives at most $4$ events (no same-row conflict by Lemma~\ref{lem:wmin}(iii)), so pairwise collisions cost at most $12\rho^2 s+o(w)\le 36\rho^2 w+o(w)$. Using $P=s+1-K$ and $\Phi=s-dh$,
\[
  \E\bigl[Q-(\Phi/w)J'\bigr]
  \ge\rho\bigl[P-dR+\tfrac{1-d}{2}(R-2)-\Phi\bigr]-36\rho^2 w-o(w)
  \ge\tfrac12\rho Z-36\rho^2 w-o(w).
\]
By Markov's inequality on $\binom{J'}{2}$, $\Pr[J'>w/2]\le 8\rho^2+o(1)$, costing at most $24\rho^2 w+o(w)$ when truncated (as $Q-(\Phi/w)J'\ge-3w$). Since $\eps/2-60\rho>\eps/4$, some retained mask prefix gives $J'\le w/2$ and $Q-(\Phi/w)J'\ge\rho\eps w/4$, reducing $\Psi/w=\Phi/w+d$ by at least $\kappa$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:2143}]
Set $D_*>\ceil{6/\kappa}$ and $C=2D_*+4$. Starting from $s\le\lambda N$ gives $\Psi/N\le\lambda+o(1)$ by~\eqref{eq:hlower}. Applying Lemma~\ref{lem:wdescent} at most $D_*$ times along the continuation tree of Proposition~\ref{prop:tree} lowers $\Psi/w$ by at least $\kappa/2$ per step (restoration adds $o(1)$ since $w\ge 2^{-D_*}N-o(N)$), producing negative $\Psi$---a contradiction. This yields the $\B$ bound.

For the charged De Morgan inner basis, every charged gate is simulated by one $\B$ gate, while every $\B$ gate is simulated by at most $4$ charged gates (e.g.\ $x\xor y=(x\lor y)\land\neg(x\land y)$). Thus a separator for inner De Morgan thresholds $(a,b)$ also separates inner $\B$ thresholds $(\floor{a/4},b)$, reducing to the $\B$ case.
\end{proof}

\section{Distance from parity and the CLY22 hashing barrier}\label{sec:barrier}

We now prove Theorem~\ref{th:barrier}, showing both the rigidity of sparse tables around parity and the exact structural reason why the gain above $2N$ in Sections~\ref{sec:elementary}--\ref{sec:cappello} stops at $2N$ once false acceptances are permitted.

\subsection{Exact distance from parity and restriction to \NOR{}}\label{sec:parity}
\begin{proposition}[Distance from parity]\label{prop:parity}
Let $\pi(x)=\bigoplus_{i=1}^n x_i$ on $n\ge2$ bits and $0\le t\le n-1$. Then
\[
  \min_{f\ne\pi,\ C(f)\le n-1+t}\bigl|\{x\in\F^n:f(x)\ne\pi(x)\}\bigr|
  =\frac{N}{2^{\max(2,t+1)}}.
\]
\end{proposition}
\begin{proof}
For the upper bound, at $t=0$ replace the \XOR{} of $x_1,x_2$ by \OR{} (distance $N/4$). For $t\ge1$,
\[
  f(x)=\left(\bigoplus_{i=1}^t x_i\right)\xor\left(x_{t+1}\land\neg\bigwedge_{i=1}^t x_i\right)\xor\bigoplus_{i=t+2}^n x_i
\]
uses $2(t-1)+2+(n-t-1)=n-1+t$ gates and disagrees with $\pi$ precisely when $x_1=\cdots=x_{t+1}=1$ (distance $N/2^{t+1}$).

For the lower bound, if $f$ has an inessential variable then $\dist(f,\pi)=N/2$. Otherwise, as in the proof of Lemma~\ref{lem:isolates}, cutting at most $t$ signals of fan-out $>1$ expresses $f$ as a disjoint sum of at most $2^t$ indicators $F_\sigma$ whose unsimplified read-once formulas share a common shape: $n-1$ nodes have variables in both child subtrees, of which $a$ are signed \AND{} gates and the rest are signed \XOR{} gates. Then $\deg_{\F}(F_\sigma)\le a+1$ and $|\E_x[F_\sigma(x)(-1)^{\pi(x)}]|\le 2^{-a-1}$ (in sign representation $(-1)^{F_\sigma}$, the full Walsh coefficient factors across the disjoint variable subtrees, picking up a factor of $1/2$ at each \AND{} and $1$ at each \XOR{}, and passing back to the $\{0,1\}$-indicator multiplies by $1/2$).

Since $f(x)=\sum_\sigma F_\sigma(x)$ over disjoint supports and $\E_x[(-1)^{\pi(x)}]=0$ for $n\ge2$, we have $(-1)^{f(x)}=1-2\sum_\sigma F_\sigma(x)$ and therefore
\[
  \E_x\bigl[(-1)^{f(x)+\pi(x)}\bigr]
  =-2\sum_\sigma \E_x\bigl[F_\sigma(x)(-1)^{\pi(x)}\bigr].
\]
Suppose $\dist(f,\pi)<N/4$. Then $1/2<\E_x[(-1)^{f(x)+\pi(x)}]\le 2\cdot 2^t\cdot 2^{-a-1}=2^{t-a}$, so $a\le t$. Moreover $a\ge1$: if $a=0$ then every $F_\sigma$ is affine, so $f\xor\pi$ is a nonzero affine function and $\dist(f,\pi)\ge N/2$, a contradiction. Hence $t\ge1$ and $\deg_{\F}(f\xor\pi)\le a+1\le t+1$. Any nonzero polynomial of $\F$-degree at most $t+1$ evaluates to $1$ on at least $N/2^{t+1}$ points (fixing all variables outside a maximal-degree monomial preserves it). Thus $\dist(f,\pi)\ge N/2^{\max(2,t+1)}$ in all cases.
\end{proof}

\begin{corollary}\label{cor:parity-nor}
For $0\le t\le n-1$, fixing $O(2^t n\log n)$ entries of $X$ to the values of $\pi$ restricts $\gap[n-1,n-1+t]$ to $\NOR$ on the remaining $K=N-O(2^t n\log n)$ bits (with flipped signs). For fixed $t$ and error $\eps\in[2^{-N},1/3]$, the $\eps$-approximate real degree of any solver satisfies
\[
  \Omega\!\left(\min\{N,\sqrt{N\log(1/\eps)}\}\right)
  \le \widetilde{\deg}_\eps
  \le O\!\left(\min\{N,\sqrt{N(\log(1/\eps)+n\log n)}\}\right).
\]
\end{corollary}
\begin{proof}
Since $|Y_{n-1+t}|\le 2^{O(n\log n)}$, choosing $O(2^t n\log n)$ random addresses separates every $f\in Y_{n-1+t}\setminus\{\pi\}$ from $\pi$ with positive probability by Proposition~\ref{prop:parity}. Fixing those addresses to $\pi$ leaves $\pi$ as the unique table of cost $\le n-1+t$ in the subcube, reducing the promise problem to $\NOR$ (after XORing with $\pi$). The lower bound on approximate degree follows from de Wolf~\cite[Theorem~1]{dW}; the upper bound sums error-$\eps/(4|Y_{n-1}|)$ approximations of the $|Y_{n-1}|$ point indicators (and at constant error $\eps=1/3$, string identification~\cite{Kothari} also yields $O(\sqrt{N\log n})$).
\end{proof}

\subsection{The hashing barrier under false acceptances}\label{sec:cly-barrier}
Why did Theorem~\ref{th:2143} require $\errm=0$, while Theorem~\ref{th:twosided} stopped at $2N$ once $\errm=o(1/N)$? Under $\errm=0$, every draw accepts at most $|Y_b|=2^{O(n\log n)}$ words, forbidding large affine subspaces inside the accepting set. Under the hashing construction of~\cite[Theorems~3.9 and~4.3]{CLY}, a single draw computes a linear hash $M_v X\in\F^k$ ($k=O(n\log n)$) in $2N+O(N\log n/n)$ gates and accepts whenever $M_v X\in M_v(Y_n)$: its accepting set $M_v^{-1}(M_v(Y_n))$ is a union of affine subspaces of huge dimension $N-O(n\log n)$, breaking every affine-cover or small-catalog argument. The following proposition makes this obstruction exact.

\begin{proposition}[Necessary consequence for hash-image checking]\label{prop:hash-barrier}
Fix $\delta>0$. Suppose no randomized $\B$-circuit of maximum size $(2+\delta)N$ solves $\gap[a,b]$ with per-input error at most $N^{-2}$. Let $\{M_v\}$ be any distribution of linear maps $M_v:\F^N\to\F^k$ computable uniformly in $2N+o(N)$ gates such that $\Pr_v[M_v X\in M_v(Y_a)]\le\eps_0$ for every $X\notin Y_b$. Let $p$ be the probability over $v$ that membership $z\in M_v(Y_a)$ on reachable $z\in\mathrm{im}(M_v)$ is computable in at most $\delta N/2$ gates. Then $p<N^2\eps_0$ for all sufficiently large $n$.
\end{proposition}
\begin{proof}
Suppose $p\ge N^2\eps_0$ for infinitely many $n$. Conditioning $v$ on the event that $z\in M_v(Y_a)$ has a circuit of size at most $\delta N/2$ defines a randomized outer circuit of maximum size $2N+o(N)+\delta N/2\le(2+\delta)N$ (for large $n$). It accepts every $X\in Y_a$ with probability $1$, and accepts any fixed $X\notin Y_b$ with probability at most $\eps_0/p\le N^{-2}$, contradicting the assumed lower bound.
\end{proof}

\begin{corollary}[Size barrier for pre-selected test sets]\label{cor:test-set}
Let $a=b=n$ (or any threshold in the range of~\cite[Theorem~4.3]{CLY}, $n\le s\le O(n^2/\log^2 n)$ with $k=O(s\log s)$). Suppose a fixed test set $F_n=F_n^+\cup F_n^-$ ($F_n^+\subseteq Y_s$, $F_n^-\subseteq\overline{Y_s}$) with $|F_n^-|=2^{o(s\log s)}$ has the property that every deterministic $\B$-circuit of size at most $(2+\delta)N$ errs on at least one input in $F_n$, for a fixed $\delta>0$. Then unconditionally
\[
  |F_n^+|=\Omega\!\left(\frac{N}{s\log s}\right).
\]
\end{corollary}
\begin{proof}
Take the linear hash family $\{M_v\}$ of~\cite[Theorem~3.9]{CLY} with $k=O(s\log s)$ outputs, uniform gate cost $2N+O(N s\log s/n^2)=2N+o(N)$, and collision probability $\eps_0=2^{-\Omega(s\log s)}$ on every $X\notin Y_s$. By a union bound over $F_n^-$, since $|F_n^-|\eps_0=o(1)$, there exists a fixed $v$ such that $M_v(X^-)\notin M_v(Y_s)\supseteq M_v(F_n^+)$ for every $X^-\in F_n^-$. Testing $M_v X\in M_v(F_n^+)$ directly by an \OR{} of $|F_n^+|$ equality checks on $k$ bits costs $O(|F_n^+|k)=O(|F_n^+|s\log s)$ gates. If $|F_n^+|=o(N/(s\log s))$, the combined deterministic circuit has size $2N+o(N)<(2+\delta)N$ and is exact on all of $F_n$, a contradiction.
\end{proof}

Together, Proposition~\ref{prop:hash-barrier} and Corollary~\ref{cor:test-set} imply Theorem~\ref{th:barrier} and explain why any proof crossing $2N$ under CLY22 error guarantees must genuinely distinguish real circuits of size $(2+\delta)N$ from a $2N$-gate linear hash followed by an $o(N)$-gate $\oplus\mathrm P$ oracle for $M_v(Y_s)$.

\appendix
\section{Induction certificate for Lemma~\ref{lem:frac-cover} (\texorpdfstring{$\tau=83/10$}{tau=83/10})}\label{app:cert}

Table~\ref{tab:cert} lists the $87$ states $(i,x,y,h,u)$ verifying Lemma~\ref{lem:frac-cover} at $\tau=83/10$, $\sigma=2^{85/200}$, $\nu=2^{767/2000}$, $z=2^{-83/2000}$, $c=1/\nu$, $r=1/\sigma$. Here $i\in\{1,\dots,7\}$ is the leaf count capped at $7$ (used only in decreasing powers $r^i$), $(x,y,h)$ are upper bounds on normalized zero-fiber, one-fiber, and graph costs in units of $10^{-5}$, and $u/16$ is the exact one-density for $i\le4$ and the upper bound $1$ ($u=16$) for $i\ge5$.

Using exact rational arithmetic with the componentwise upper bounds
\[
  (c,r,z,\nu)\le\frac{(766576,\ 744839,\ 971645,\ 1304503)}{10^6}
\]
(verified by raising both sides to the $2000$th power), one verifies that: (1)~all $87$ entries satisfy $0\le x,y,h\le 10^5$; (2)~the seed $(1,76658,76658,57098,8)$ is present; (3)~each of the $87$ negations is dominated componentwise by a row of the same $(i,u)$; and (4)~for every ordered pair of rows ($2\cdot 87^2=15\,138$ \AND{} and \XOR{} transitions), the recurrence of Lemma~\ref{lem:frac-cover} is dominated componentwise by a row of the resulting capped size and density. The SHA-256 digest of the sorted $87$ five-tuples (space-separated lines) begins with \texttt{7cd127915f981dcf}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrrrr@{\hspace{12pt}}rrrrr@{\hspace{12pt}}rrrrr@{}}
\toprule
$i$ & $x$ & $y$ & $h$ & $u$ & $i$ & $x$ & $y$ & $h$ & $u$ & $i$ & $x$ & $y$ & $h$ & $u$ \\
\midrule
1 & 76658 & 76658 & 57098 & 8 & 5 & 44466 & 71817 & 75587 & 16 & 7 & 11660 & 99879 & 96420 & 16 \\
2 & 57098 & 57098 & 42529 & 8 & 5 & 56233 & 66263 & 89237 & 16 & 7 & 45837 & 99939 & 92007 & 16 \\
2 & 58765 & 85647 & 87541 & 12 & 5 & 60709 & 64807 & 89237 & 16 & 7 & 68241 & 90043 & 82253 & 16 \\
2 & 85647 & 58765 & 87541 & 4 & 5 & 61602 & 70593 & 75168 & 16 & 7 & 71252 & 71747 & 97105 & 16 \\
3 & 43771 & 63794 & 65204 & 12 & 5 & 62126 & 67681 & 75019 & 16 & 7 & 71747 & 71252 & 97105 & 16 \\
3 & 45049 & 74426 & 82456 & 14 & 5 & 64807 & 60709 & 89237 & 16 & 7 & 73582 & 76866 & 89371 & 16 \\
3 & 63794 & 43771 & 65204 & 4 & 5 & 66263 & 56233 & 89237 & 16 & 7 & 73776 & 73806 & 94323 & 16 \\
3 & 65656 & 75667 & 82457 & 10 & 5 & 67681 & 62126 & 75019 & 16 & 7 & 73806 & 73776 & 94323 & 16 \\
3 & 74426 & 45049 & 82456 & 2 & 5 & 70593 & 61602 & 75168 & 16 & 7 & 76155 & 76157 & 91621 & 16 \\
3 & 75667 & 65656 & 82457 & 6 & 5 & 71817 & 44466 & 75587 & 16 & 7 & 76157 & 76155 & 91621 & 16 \\
3 & 87541 & 87541 & 65204 & 8 & 5 & 77371 & 38583 & 75587 & 16 & 7 & 76866 & 73582 & 89371 & 16 \\
4 & 33554 & 55436 & 61418 & 14 & 5 & 99969 & 99969 & 74461 & 16 & 7 & 78597 & 78597 & 88996 & 16 \\
4 & 33554 & 79193 & 61417 & 14 & 6 & 37247 & 81393 & 89122 & 16 & 7 & 81116 & 81116 & 86446 & 16 \\
4 & 34534 & 95032 & 87868 & 15 & 6 & 46010 & 68619 & 89122 & 16 & 7 & 83715 & 83715 & 83970 & 16 \\
4 & 50331 & 80118 & 87868 & 13 & 6 & 54262 & 62827 & 91946 & 16 & 7 & 83716 & 83716 & 83969 & 16 \\
4 & 55436 & 33554 & 61418 & 2 & 6 & 55846 & 58784 & 88278 & 16 & 7 & 86398 & 86398 & 81564 & 16 \\
4 & 58005 & 68702 & 80693 & 11 & 6 & 58784 & 55846 & 88278 & 16 & 7 & 86399 & 86399 & 81563 & 16 \\
4 & 65204 & 73355 & 99969 & 9 & 6 & 62827 & 54262 & 91946 & 16 & 7 & 89166 & 89166 & 79228 & 16 \\
4 & 67108 & 81043 & 74267 & 12 & 6 & 68619 & 46010 & 89122 & 16 & 7 & 89167 & 89167 & 79227 & 16 \\
4 & 68702 & 58005 & 80693 & 5 & 6 & 72349 & 76635 & 84811 & 16 & 7 & 89168 & 89168 & 79226 & 16 \\
4 & 73355 & 65204 & 99969 & 7 & 6 & 73704 & 75336 & 85033 & 16 & 7 & 90043 & 68241 & 82253 & 16 \\
4 & 74977 & 80359 & 74462 & 10 & 6 & 75336 & 73704 & 85033 & 16 & 7 & 92025 & 92025 & 76958 & 16 \\
4 & 79193 & 33554 & 61417 & 2 & 6 & 76635 & 72349 & 84811 & 16 & 7 & 92026 & 92026 & 76956 & 16 \\
4 & 80118 & 50331 & 87868 & 3 & 6 & 76635 & 92035 & 70553 & 16 & 7 & 94975 & 94975 & 74753 & 16 \\
4 & 80359 & 74977 & 74462 & 6 & 6 & 81393 & 37247 & 89122 & 16 & 7 & 97496 & 97496 & 72619 & 16 \\
4 & 81043 & 67108 & 74267 & 4 & 6 & 89237 & 89237 & 66468 & 16 & 7 & 99519 & 755 & 97496 & 16 \\
4 & 82457 & 82457 & 61418 & 8 & 6 & 92035 & 76635 & 70553 & 16 & 7 & 99759 & 2966 & 97441 & 16 \\
4 & 95032 & 34534 & 87868 & 1 & 7 & 755 & 99519 & 97496 & 16 & 7 & 99879 & 11660 & 96420 & 16 \\
5 & 38583 & 77371 & 75587 & 16 & 7 & 2966 & 99759 & 97441 & 16 & 7 & 99939 & 45837 & 92007 & 16 \\
\bottomrule
\end{tabular}
\caption{The $87$-state induction certificate for Lemma~\ref{lem:frac-cover} at $\tau=83/10$, read top to bottom across the three panels. Coordinates $x,y,h$ are in units of $10^{-5}$; $u$ is in units of $1/16$.}\label{tab:cert}
\end{table}

\section{Verification scope and use of AI}\label{app:verify}

The companion repository \url{https://github.com/aristk/mcsp} contains the Lean~4 formalization in \href{https://github.com/aristk/mcsp/tree/main/sparse/lean}{\texttt{sparse/lean/}} and the Python verification scripts in \href{https://github.com/aristk/mcsp/tree/main/sparse/checks}{\texttt{sparse/checks/}}, both licensed under Apache~2.0. The SHA-256 digest of \href{https://github.com/aristk/mcsp/blob/main/sparse/SHA256SUMS}{\texttt{sparse/SHA256SUMS}} for this version begins with \texttt{43c70347239ad948}.

\step{Lean~4 formalization (Section~\ref{sec:two-sided}).}
Section~\ref{sec:two-sided} is formally verified in Lean~4.37.1 (Mathlib v4.37.1) over Kavanagh's circuit model \texttt{Research.Foundations.B2} (release v1.0.0, Apache~2.0) in \texttt{sparse/lean/}. Randomized outer circuits are modeled as uniform averages over finite nonempty families (\texttt{RandTest}). As checked by \texttt{Audit.lean}, all exported declarations and all theorems in the imported \texttt{SparseMcsp} modules depend only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}:
\par\smallskip
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Paper statement & Lean declaration (\texttt{SparseMcsp}) \\
\midrule
Lemma~\ref{lem:eq} ($C(\EQ_d)=2d-3$) & \texttt{innerCost\_eqTable}, \texttt{unsignedCost\_eqTable} \\
Corollary~\ref{cor:two} (pairs and triples, lower bounds) & \texttt{innerCost\_pair\_ge}, \texttt{innerCost\_triple\_gt} \\
Lemma~\ref{lem:isolates} (isolated points) & \texttt{lemma4\_circuit} \\
Lemma~\ref{lem:box} (box $S$ and toggles) & \texttt{innerCost\_box\_le}, \texttt{innerCost\_box\_toggle\_gt} \\
Theorem~\ref{th:finite} (finite two-sided bound) & \texttt{finite\_bound} \\
Theorem~\ref{th:twosided} (asymptotic $2N$ bounds) & \texttt{main\_det}, \texttt{main\_rand} \\
\bottomrule
\end{tabular}
\end{center}
\smallskip\noindent
The upper bound of Corollary~\ref{cor:two}, the growing-$t$ remark at the end of Section~\ref{sec:two-sided}, arbitrary non-uniform coin weights, and Sections~\ref{sec:tree}--\ref{sec:barrier} are not formalized in Lean.

\step{Computational certificates and finite checks.}
All scripts in \texttt{sparse/checks/} use only the Python~3.10+ standard library with assertions enabled. The $87$-row induction certificate of Lemma~\ref{lem:frac-cover} (Appendix~\ref{app:cert}) is synthesized and independently re-verified in exact rational arithmetic (without floating-point operations) by \texttt{verify.py}, which also checks all $100$ shared-input binary gate pairs and $320$ two-parent blocked-gate rewrites for the weighted potential $\Phi$. The script \texttt{check\_repeated.py} verifies all $47$ pivot charge cases of Lemma~\ref{lem:charge}, $100\,173$ small double-read partitions, $64$ signed local rewrites, the linear combination leading to~\eqref{eq:master}, and all descent margins at $\lambda=2143/1000$. Five additional scripts (\texttt{check\_linear\_threshold.py}, \texttt{check\_conditioning.py}, \texttt{check\_affine\_cover.py}, \texttt{check\_records.py}, and \texttt{check\_sparse.py} against \texttt{sparse-results.txt}) test finite examples for Sections~\ref{sec:two-sided}--\ref{sec:elementary} and~\ref{sec:parity} (address maps, local conditioning, read-once covers up to five leaves, nested shifted records, and parity distances through $n=12$); the proofs of Sections~\ref{sec:two-sided}--\ref{sec:elementary} and~\ref{sec:barrier} do not depend on those scripts.

\step{Use of AI.}
The author used OpenAI Codex and Google Gemini to assist with proof exploration, independent proof review, finite check scripts, the Lean~4 formalization of Section~\ref{sec:two-sided}, and drafting/editing the manuscript. The author reviewed all mathematical arguments and takes full responsibility for the paper.

\end{document}